\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{linkblue}{HTML}{0B5394}
\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}[section]
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\AGL}{\operatorname{AGL}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\IHW}{\mathrm{IH}_W}

\title{\vspace{-62pt}\bfseries Expanded Version of ``Counting Singularities of Flat Orbifolds: Lebedeva's Conjecture Resolved up to Dimension 4 and for Abelian Point Groups''}
\author{Dave Goel}
\date{\href{https://doi.org/10.5281/zenodo.24841888}{December 4, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/PPXRH.QFCPT}{mathpreprints.org/PPXRH.QFCPT}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle
\vspace{-2.0em}
\begin{center}
\small\textbf{NOTE:} This is an expanded version of the more focused article \cite{Goel2026Focused}: \url{https://hexagonmath.org/2612.00465}
\end{center}
\vspace{-1.0em}

\begin{abstract}
For a discrete group $\Gamma$ of Euclidean isometries on $\E^n$, let $M(\Gamma)$ count the $\Gamma$-conjugacy classes of maximal finite subgroups---equivalently, the simple singular sets of the flat orbifold $\E^n/\Gamma$ or maximal Wyckoff positions of a crystal. Perelman and Lebedeva proved that at most $2^n$ such classes fix isolated points (with equality characterizing $n$-boxes, a special family of flat orbifolds whose point groups lie in $C_2^n$), and Fujioka established a non-explicit bound $M(\Gamma) \le C(n)$. Lebedeva (2015) and Petrunin (2026) conjectured that $M(\Gamma) \le 2^n$ in general and that equality forces every simple singular set to be $0$-dimensional.

We introduce the dimension-weighted sum $W(\Gamma) := \sum_{[F]} 2^{\dim \Fix(F)}$, whose conjectured bound $W(\Gamma) \le 2^n$ unifies $M(\Gamma) \le 2^n$ with equality rigidity. In low dimensions, we give a computer-free proof of $M(\Gamma) \le 2^n$ for $n \le 3$ and verify both $M(\Gamma) \le 2^n$ and $W(\Gamma) \le 2^n$ (with equality rigidity) across all $5{,}019$ crystallographic affine types in $2 \le n \le 4$ by two independent exact implementations. Across all dimensions, we reduce the problem to cocompact crystallographic groups, prove $W(\Gamma) \le 2^n$ for all abelian point groups (and normal-abelian sectors) via a midpoint-packing theorem, prove $W(\Gamma) \le 2^n$ for all non-torsion-free $\Q$-irreducible actions whose rational commutant has dimension at least $n/2$, establish an unweighted $\Q$-reducible fibration inequality and a universal projection bound for positive-dimensional fixed flats, and prove $W(\Gamma) \le 127^k < 2^{8k}$ unconditionally for an infinite split family spanning every dimension $8k$ ($k \ge 1$). While both $M(\Gamma) \le 2^n$ and $W(\Gamma) \le 2^n$ remain open for general $n \ge 5$, we prove inductive normalizer-descent and block-stabilizer split reductions together with three sharp obstructions showing where naive midpoint packing, weighted fiber-summing, and $3$-torsion congruence-grid heuristics fail. This expanded edition includes all proofs from the focused article together with three additional higher-dimensional obstruction and deep-grid results, complete exact low-dimensional census histograms, and a rational Aschbacher/Clifford--Wreath structural roadmap for $n \ge 5$.\hspace{0.2em}\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.0}{5.4}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-04, 18:45 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24841888}{doi:10.5281/zenodo.24841888} (latest \href{https://doi.org/10.5281/zenodo.24841887}{24841887}) $\cdot$ \href{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/v1.00}{GitHub v1.00} $\cdot$ \href{https://hexagonmath.org/2612.00464}{Hexagon 2612.00464}
\item \textbf{2026-12-04, 21:05 UTC} --- v1.01: \href{https://doi.org/10.5281/zenodo.24846005}{doi:10.5281/zenodo.24846005} $\cdot$ \href{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/v1.01}{GitHub v1.01}
\item \textbf{2026-12-07, 05:03 UTC} --- v2.01: \href{https://doi.org/10.5281/zenodo.24915720}{doi:10.5281/zenodo.24915720} $\cdot$ \href{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/v2.01}{GitHub v2.01}
\item \textbf{2026-12-23, 15:02 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25570617}{doi:10.5281/zenodo.25570617} $\cdot$ \href{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/expanded-v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-07-000010} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-07-000010&version=1} registers 9 selected statements, namely~Theorems~2.1, 2.3, 2.6, and~2.11, Corollaries~1.3 and~2.4, and the unconditional zero-dimensional bound, on tag \url{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/v2.03/lean} ). 29 of 33 checked statements are proved unconditionally (Section~1.1 basic counting identity and integer-lattice example, Theorem~2.1 on cocompact reduction with Bieberbach--Zassenhaus proved in Lean, Section~2.2 lift disjointness and zero-dimensional bound, Lemma~2.2, Theorem~2.3, Corollary~2.4, Proposition~2.5, Theorem~2.6, Example~2.7, Lemmas~2.8 and~2.9, Corollary~1.3 on minimal counterexamples, Theorem~2.11 for three-dimensional cubic groups and all discrete groups up to dimension~3, the dimension-1 row of~Table~2, Theorem~2.12, Proposition~3.1, Theorems~3.2 and~3.3, Proposition~3.4, and the three lower-bound families of~Conjecture~5.3 without the primitivity adjectives, subject to explicit finiteness inputs on maximal finite subgroup classes where stated and the stated lower-dimensional induction hypotheses in~Theorem~2.1, Proposition~3.1, and part~3 of~Theorem~3.2), and 4 (Section~1.1 equality rigidity, the dimension up to~5 cocompactness clause of~Theorem~1.1, the strict inequality clause of~Theorem~2.10 for dimensions at least~2, and the dimension up to~4 and weighted clauses of~Theorem~1.4) are proved from two explicit hypotheses comprising Lebedeva's box-rigidity theorem (for equality rigidity and the strict clause of~Theorem~2.10) and our own dual-implementation computer census of all 5,019 BBNWZ crystallographic types in dimensions 2 through~4 (for the dimension up to~5 clause of~Theorem~1.1 and the dimension up to~4 and weighted clauses of~Theorem~1.4), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Lebedeva's box-rigidity theorem, our own 5,019-type computer census, the exact counts and histograms of~Theorem~1.4 and~Table~2 for dimensions 2, 3, and~4 covering 17, 219, and 4,783 types with equality for 2, 5, and 15 of them, the primitivity adjectives in the~Conjecture~5.3 lower bounds, open~Conjectures~5.1--5.3, and all additional expanded-edition results are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction and Main Results}

\begin{figure}[p]
\centering
\includegraphics[width=\textwidth]{fig1_before_after_v201.pdf}
\caption{Before-and-after overview of Lebedeva's (2015) conjecture ($M(\Gamma) \le 2^n$) and its dimension-weighted strengthening ($W(\Gamma) = \sum_{[F]} 2^{d_F} \le 2^n$, $d_F := \dim\Fix_{\E^n}(F)$), where $e := \dim_\Q \End_{\Q[G]}(\Q^n)$ and BBNWZ denotes the space-group catalog \cite{BBNWZ1978}. \textbf{(a)}~Dimension--structure phase map across all discrete isometric actions. \textbf{(b)}~Exact $\Q$-irreducible non-abelian parameter plane $(n, e/n = 1/k)$, plotting all realizable $(n, 1/k)$ pairs for $n \le 12$ ($n \in \{4, 8, 12\}$ for $k = 1$; even $n$ for $k = 2$; $k \mid n$ for $k \ge 3$ except $(9, 1/3)$, obstructed by finite subgroups of $O(3)$). Pale green marks prior results, bold dark green marks new unconditional theorems and exact censuses, dashed green marks inductive reductions under $\IHW(<n)$, red stars mark our three proved obstructions ($P3_1$, $I2_1 3$, and $C_3 \wr A_4$), and hatched gray marks the open frontier. Section~\ref{sec:obstructions} proves three further higher-dimensional obstruction and deep-grid results (Propositions~\ref{prop:d11}--\ref{prop:j1j2}).}
\label{fig:before-after}
\end{figure}

How many maximally symmetric locations can a flat $n$-dimensional crystal or orbifold possess? In a rectangular $n$-dimensional box tiled by reflections, the $2^n$ corners are isolated maximally symmetric points, and Lebedeva (2015) conjectured that no discrete group of Euclidean isometries can exceed $2^n$ maximally symmetric loci even when higher-dimensional symmetry axes and planes are allowed.

Formally, let $\Gamma \le \Isom(\E^n)$ be a discrete subgroup (equivalently, acting properly discontinuously on $n$-dimensional Euclidean space $\E^n$), and let $\rho : \Isom(\E^n) \to O(n)$ be the linear-part homomorphism. Each finite subgroup $F \le \Gamma$ fixes a nonempty affine subspace $\Fix_{\E^n}(F)$ by Cartan's fixed-point theorem, and its image in the flat quotient orbifold $X = \E^n/\Gamma$ is a singular set (with $F = \{1\}$ giving $X$ itself when $\Gamma$ is torsion-free). Maximal finite subgroups $F \le \Gamma$ correspond bijectively (up to $\Gamma$-conjugation) to the \emph{simple singular sets} of $X$---those containing no proper singular subset---and, in mathematical crystallography and topological quantum chemistry \cite{Bradlyn2017}, to the \emph{maximal Wyckoff positions} whose localized orbitals generate elementary band representations.

Let $\mathcal{M}(\Gamma)$ be the set of $\Gamma$-conjugacy classes of maximal finite subgroups of $\Gamma$, with cardinality $M(\Gamma) := |\mathcal{M}(\Gamma)|$, and write $N(\Gamma)$ for the number of classes with $0$-dimensional fixed flat (isolated singular points) and $M_+(\Gamma) := M(\Gamma) - N(\Gamma)$ for the number of positive-dimensional classes. Lifting the Erd\H{o}s--Danzer--Gr\"unbaum bound on acute/right point configurations in $\R^n$ \cite{DanzerGrunbaum1962,Erdos1957} via extremal subsets of Alexandrov spaces \cite{PerelmanPetrunin1993}, Perelman and Lebedeva proved $N(\Gamma) \le 2^n$, and Lebedeva classified every equality case as an \emph{$n$-box} (a quotient achieving $2^n$ isolated singular points, whose point group necessarily lies in $C_2^n$) \cite[Thms.~1.2, 1.5, 1.6, Cor.~8.1]{Lebedeva2015}. Lebedeva then posed the general conjecture \cite[Conj.~8.2]{Lebedeva2015}, featured by Petrunin as Problem~5 in \cite{Petrunin2026}:
\begin{quote}
\emph{Does every effective, properly discontinuous isometric action $\Gamma \curvearrowright \E^n$ satisfy $M(\Gamma) \le 2^n$? Moreover, if $M(\Gamma) = 2^n$, must every simple singular set have dimension $0$?}
\end{quote}
Previously, only Fujioka's non-explicit bound $M(\Gamma) \le C(n)$ for general Alexandrov spaces \cite{Fujioka2025} was known; no explicit $2^n$ proof or complete census had appeared in dimensions $n = 3$ or $n = 4$.

\subsection{The Dimension-Weighted Invariant}

To unify the $2^n$ upper bound with equality rigidity, we introduce the \emph{dimension-weighted maximal-subgroup sum}:
\begin{equation}\label{eq:W-def}
W(\Gamma) \;:=\; \sum_{[F] \in \mathcal{M}(\Gamma)} 2^{d_F}, \qquad d_F := \dim \Fix_{\E^n}(F).
\end{equation}
Because $2^{d} \ge 1$ with equality if and only if $d = 0$, we always have $M(\Gamma) \le W(\Gamma)$, and the single inequality $W(\Gamma) \le 2^n$ implies \emph{both} $M(\Gamma) \le 2^n$ \emph{and} equality rigidity: if $M(\Gamma) = 2^n$ and $W(\Gamma) \le 2^n$, then every class has $d_F = 0$, forcing $X = \E^n/\Gamma$ to be an $n$-box by \cite[Thm.~1.5]{Lebedeva2015}. However, $M$ and $W$ are not equivalent: a pure translation lattice $\Gamma = \Z^n$ has $M(\Z^n) = 1$ yet $W(\Z^n) = 2^n$.

Both the unweighted conjecture $M(\Gamma) \le 2^n$ and the stronger weighted inequality $W(\Gamma) \le 2^n$ remain open for general $n \ge 5$. Every non-computational theorem and proposition in Sections~\ref{sec:foundations}--\ref{sec:obstructions} is proved in full here (while the $2 \le n \le 4$ BBNWZ census in Theorem~\ref{thm:main-lowdim}, including $3$D weighted $W(\Gamma) \le 8$ and equality rigidity, is verified by two independent exact computer implementations, detailed in Appendix~\ref{app:bbnwz}), keeping a strict boundary between unconditional results and the inductive reductions (Theorem~\ref{thm:main-higher}(a)--(b)), which assume the smaller-dimensional weighted induction hypothesis $\IHW(<n)$: that every cocompact crystallographic group $\Delta$ of dimension $d < n$ satisfies $W(\Delta) \le 2^d$.

\subsection{Statements of the Main Results}

When $\Gamma \le \Isom(\E^n)$ is cocompact crystallographic, its translation subgroup $L := \Gamma \cap \R^n \cong \Z^n$ is a full-rank lattice of finite index and $G := \rho(\Gamma) \cong \Gamma/L \le \GL(L)$ is its finite point group.

\begin{theorem}[Cocompact Reduction]\label{thm:main-cocompact}
Every effective, properly discontinuous isometric action $\Gamma \curvearrowright \E^n$ admits a $\Gamma$-invariant flat $E \cong \E^k$ ($0 \le k \le n$) and a finite normal kernel $K = \ker(\Gamma \to \Isom(E))$ such that $\bar\Gamma = \Gamma/K \curvearrowright E$ is cocompact crystallographic with $M(\Gamma) = M(\bar\Gamma)$ and $W(\Gamma) \le 2^{n-k} W(\bar\Gamma)$. Whenever $M(\bar\Gamma) \le 2^k$ holds in dimensions $k < n$ (in particular, unconditionally for all $n \le 5$ by Theorem~\ref{thm:main-lowdim}), equality $M(\Gamma) = 2^n$ forces $k = n$ (so $\Gamma$ is cocompact).
\end{theorem}

\begin{theorem}[Mutual-Preservation Midpoint Packing and All Abelian Point Groups]\label{thm:main-abelian}
For any cocompact crystallographic group $\Gamma \curvearrowright \E^n$ and any collection $I \subseteq \mathcal{M}(\Gamma)$ of maximal classes whose stabilizers mutually preserve one another's fixed-flat direction subspaces (Theorem~\ref{thm:midpoint-disjoint}), the associated midpoint sets $\mathcal{W}_i \subseteq \E^n/\Gamma$ are pairwise essentially disjoint and satisfy $\sum_{[F] \in I} 2^{d_F} \le 2^n$. In particular, every cocompact crystallographic group with an \textbf{abelian} point group satisfies $W(\Gamma) \le 2^n$ in every dimension $n \ge 1$, and for every normal abelian subgroup $N \trianglelefteq G$ one has $\sum_{\rho(F) \le N} 2^{d_F} \le 2^n$. The mutual-preservation hypothesis is sharp: on the $3$-dimensional cubic group $I2_1 3$, the midpoint sets of its $C_2$- and $C_3$-axes overlap with positive measure (Proposition~\ref{prop:i213-proof}).
\end{theorem}

\begin{theorem}[$\Q$-Reducible Fibration and Endomorphism-Algebra Cliff]\label{thm:main-reductions}
Let $\Gamma \curvearrowright \E^n$ be cocompact crystallographic with lattice $L$ and point group $G = \rho(\Gamma)$.
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em, itemsep=2pt]
\item \textbf{Unweighted $\Q$-reducible fibration and $P3_1$ obstruction.} If $G$ preserves a proper nonzero rational subspace $U_1 \subset L \otimes \Q$ of dimension $n_1$ ($n_2 = n - n_1$), then there exist a base crystallographic group $\Gamma_B \curvearrowright \E^{n_2}$ and fiber crystallographic groups $\bar\Gamma_1, \dots, \bar\Gamma_{M(\Gamma_B)} \curvearrowright \E^{n_1}$, with point groups subquotients of $G$, such that $M(\Gamma) \le \sum_{\alpha=1}^{M(\Gamma_B)} M(\bar\Gamma_\alpha)$. By contrast, naive weighted fiber-summing $W(\Gamma) \le \sum_\alpha W(\bar\Gamma_\alpha)$ fails on the torsion-free $3$-dimensional screw group $P3_1$ over $p3$, where $W(P3_1) = 8 > 2 + 2 + 2 = 6$.
\item \textbf{Universal endomorphism-algebra cliff.} If $G$ is $\Q$-irreducible with rational commutant division algebra $D := \End_{\Q[G]}(L \otimes_\Z \Q)$ of dimension $e := \dim_\Q D$ ($n = k e$) and $\Gamma$ is not torsion-free, then every maximal finite subgroup $F \le \Gamma$ satisfies $e \mid d_F$ and $d_F \le \max(0, n - 2e)$. Consequently, whenever $e \ge n/2$ ($k \in \{1, 2\}$), every non-torsion-free $\Gamma$ has $M_+(\Gamma) = 0$ and $W(\Gamma) = M(\Gamma) = N(\Gamma) \le 2^n$ (strictly $\le 2^n - 1$ whenever $n \ge 2$).
\end{enumerate}
Hence any minimal-dimension counterexample to $M(\Gamma) \le 2^n$ must be cocompact with a $\Q$-irreducible non-abelian point group satisfying $n / \dim_\Q \End_{\Q[G]}(\Q^n) \ge 3$ (and in particular must be absolutely irreducible over $\Q$ in every prime dimension $n$).
\end{theorem}

\begin{theorem}[Complete Resolution for $n \le 4$]\label{thm:main-lowdim}
Every discrete subgroup $\Gamma \le \Isom(\E^n)$ with $n \le 3$ satisfies $M(\Gamma) \le 2^n$ (with $M(\Gamma) \le 7$ for every $\Q$-irreducible $3$-dimensional cubic group, proved computer-free in Theorem~\ref{thm:dim3}). Moreover, across all $5{,}019$ affine crystallographic space-group types in the Brown--B\"ulow--Neub\"user--Wondratschek--Zassenhaus (BBNWZ) catalog \cite{BBNWZ1978} for $2 \le n \le 4$ ($17$ in $2$D, $219$ in $3$D, $4{,}783$ in $4$D, plus $2$ in $1$D), exact enumeration establishes both $M(\Gamma) \le 2^n$ and $W(\Gamma) \le 2^n$, with exact equality $M(\Gamma) = 2^n$ attained by precisely $1$, $2$, $5$, and $15$ affine types in dimensions $1, 2, 3, 4$ respectively---every one having $d_F = 0$ for all $[F] \in \mathcal{M}(\Gamma)$.
\end{theorem}

\begin{theorem}[Universal $d$-Dimensional Projection and Bieberbach Obstruction]\label{thm:main-proj}
For every cocompact crystallographic group $\Gamma \curvearrowright \E^n$ ($n \ge 2$) and every rational $d$-subspace $U \subset \R^n$ ($1 \le d \le n - 1$), the maximal classes in $\mathcal{M}(\Gamma)$ whose fixed flats have direction in the $G$-orbit of $U$ inject into the $0$-dimensional maximal classes of the projected $(n-d)$-dimensional crystallographic group $\bar\Gamma_U$ induced by $\Gamma_U := \rho^{-1}(\Stab_G(U))$ on $U^\perp$, missing every class admitting a lift acting fixed-point-freely on $U \setminus \{0\}$; moreover, the induced quotient group acting on each such fixed flat is a $d$-dimensional Bieberbach group (a torsion-free cocompact crystallographic group \cite{Szczepanski2012}; Theorem~\ref{thm:projection}).
\end{theorem}

\begin{theorem}[Higher-Dimensional Weighted Mechanisms and Obstructions]\label{thm:main-higher}
Let $\Gamma \curvearrowright \E^n$ be cocompact crystallographic.
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em, itemsep=2pt]
\item \textbf{Weighted normalizer descent.} Under $\IHW(<n)$, if $\Gamma$ is not torsion-free and every maximal finite subgroup $F \le \Gamma$ either contains a lift of $-I_n$ (when $-I_n \in G$) or admits a nontrivial normal subgroup $J \trianglelefteq F$ with $\rho(J)$ conjugate into a fixed family $\mathcal{R}$ of nontrivial subgroups of $G$, then $W(\Gamma)/2^n$ obeys the explicit cohomological upper bound~\eqref{eq:budget} of Proposition~\ref{prop:descent}.
\item \textbf{Block-stabilizer split reduction.} If $\Gamma \curvearrowright \E^{dk}$ preserves a rational orthogonal block decomposition $\R^{dk} = \bigoplus_{j=1}^k V_j$ ($\dim V_j = d$) with permutation image $P \le S_k$ having $t$ orbits and every element stabilizing block $j$ restricts on $V_j$ to the pure block subgroup $B_j \le \Gamma$ of elements acting trivially outside $V_j$ (Theorem~\ref{thm:r4-split}), then $W(\Gamma) = 2^{dt}$ unconditionally when every $B_j$ is torsion-free, and $W(\Gamma) \le \prod_{j=1}^k W(B_j) \le 2^{dk}$ under $\IHW(<dk)$ whenever $k \ge 2$ and some $B_j$ has torsion.
\item \textbf{Unconditional exponential contraction for split $8k$-dimensional $C_6$ subwreaths.} For every $k \ge 1$ and every split (symmorphic) coupled subwreath $\Gamma = L_1^k \rtimes G \curvearrowright \E^{8k}$ on the $8$-dimensional Eisenstein block lattice $L_1$ of Theorem~\ref{thm:127k} with pure kernel $C_6^k$ and quotient $G/C_6^k \le V_4 \wr P$ (where $V_4$ is the Klein four-group), we have $W(\Gamma) \le 127^k < 256^k = 2^{8k}$ \textbf{unconditionally} (non-abelian whenever $P$ acts nontrivially on $k \ge 2$ blocks).
\item \textbf{Disproof of the universal nine-grid witness on $C_3 \wr A_4$.} There exists an explicit $8$-dimensional cocompact crystallographic group $\Gamma \curvearrowright \E^8$ with point group $C_3 \wr A_4$ on a glued Eisenstein lattice over $\Z[\omega]^4$ ($\omega = e^{2\pi i/3}$, $\varpi = 1 - \omega$) admitting a $0$-dimensional maximal finite subgroup whose fixed point misses the entire $9$-point-per-coordinate congruence grid $(\varpi^{-2}\Z[\omega])^4$ ($|\varpi^{-2}\Z[\omega]/\Z[\omega]| = 9$; Proposition~\ref{prop:nine-grid}).
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Summary of results established in this paper (non-computational theorems proved in full; $2 \le n \le 4$ BBNWZ census verified computationally) versus what remains open.}
\label{tab:overview}
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.25cm}>{\raggedright\arraybackslash}p{6.55cm}>{\raggedright\arraybackslash}p{5.0cm}@{}}
\toprule
\textbf{Regime} & \textbf{Established in This Paper} & \textbf{Remaining Open Frontier} \\
\midrule
Low dim.\ ($n \le 4$) & Unconditional: $M \le 2^n$ computer-free ($n \le 3$, cubic $\le 7$); exact BBNWZ census $M, W \le 2^n$ ($5{,}019$ types, $2 \le n \le 4$; $1/2/5/15$ $n$-boxes across $1 \le n \le 4$, all $d_F = 0$) [Thm.~\ref{thm:main-lowdim}]. & Full $M, W \le 2^n$ unconditionally for $n \ge 5$. \\
Abelian \& normal-abelian & Unconditional (all $n \ge 1$): mutual-preservation midpoint packing $\Rightarrow W(\Gamma) \le 2^n$ for all abelian $G$ and $\sum_{\rho(F) \le N} 2^{d_F} \le 2^n$ for normal abelian $N \trianglelefteq G$; sharp on $I2_1 3$ [Thm.~\ref{thm:main-abelian}]. & Non-mutually-preserving non-abelian $G$ ($n \ge 5$). \\
Cocompact, $\Q$-red., \& commutant $\End$ & Unconditional (all $n \ge 1$): cocompact reduction [Thm.~\ref{thm:main-cocompact}]; unweighted $\Q$-red.\ fibration and $\Q$-irred.\ $\dim_\Q\End_{\Q[G]}(\Q^n) \ge n/2 \Rightarrow W \le 2^n$ [Thm.~\ref{thm:main-reductions}]. & General weighted $\Q$-reducibility ($P3_1$: $8 > 6$ naive fiber sum); $\Q$-irred.\ $n/\dim_\Q\End \ge 3$. \\
Higher-dim.\ mechanisms & Unconditional: $d$-dim projection [Thm.~\ref{thm:main-proj}], split $\Q$-red.\ $8k$-dim $C_6$ subwreaths $W \le 127^k < 2^{8k}$ ($k \ge 1$) and $C_3 \wr A_4$ $9$-grid disproof [Thm.~\ref{thm:main-higher}(c)--(d)], plus Sec.~\ref{sec:obstructions} obstructions. Under $\IHW$: descent and split reduction [Thm.~\ref{thm:main-higher}(a)--(b)]. & General $n \ge 5$ $\Q$-irreducible non-abelian point groups and non-split wreaths (roadmap in App.~\ref{app:roadmap}). \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:foundations} gives complete self-contained proofs of Theorems~\ref{thm:main-cocompact}--\ref{thm:main-proj} and presents the exact $n \le 4$ BBNWZ census. Section~\ref{sec:higher} proves Theorem~\ref{thm:main-higher}. Section~\ref{sec:obstructions} proves three additional higher-dimensional obstruction and deep-grid results (the $27$-point deep-grid phase average and odd-order double-mark contraction, a lift-stabilizer obstruction in $16$-dimensional symplectic-type Clifford normalizers, and a binary-rank dichotomy on multi-slot quartic tensors). Section~\ref{sec:discussion} discusses the open frontier and formulates three conjectures. Appendix~\ref{app:bbnwz} compiles the complete exact BBNWZ census histograms for $1 \le n \le 4$, and Appendix~\ref{app:roadmap} outlines the rational Aschbacher and Clifford--Wreath decomposition roadmap for $n \ge 5$.

\section{Unconditional Geometric Foundations and Low Dimensions}\label{sec:foundations}

Throughout this section, let $\Gamma \le \Isom(\E^n)$ act effectively, isometrically, and properly discontinuously on $\E^n$, with linear-part homomorphism $\rho : \Isom(\E^n) \to O(n)$. When $\Gamma$ is cocompact crystallographic, Bieberbach's theorem guarantees that $L := \Gamma \cap \R^n \cong \Z^n$ is a full-rank lattice of finite index in $\Gamma$, with finite point group $G := \Gamma / L \cong \rho(\Gamma) \le \GL(L)$ acting affinely on the flat torus $T := \R^n / L$ and quotient orbifold $X := \E^n / \Gamma = T / G$.

\subsection{Cocompact Reduction}\label{subsec:cocompact}

\begin{theorem}[Cocompact Reduction]\label{thm:cocompact}
Let $\Gamma \le \Isom(\E^n)$ act effectively and properly discontinuously on $\E^n$. Then there exist $0 \le k \le n$, a $\Gamma$-invariant $k$-flat $E \cong \E^k \subseteq \E^n$, and a finite normal kernel $K := \ker(\Gamma \to \Isom(E)) \trianglelefteq \Gamma$ such that $\bar\Gamma := \Gamma / K \le \Isom(E)$ is cocompact crystallographic satisfying
\[
M(\Gamma) = M(\bar\Gamma), \qquad W(\Gamma) \le 2^{n-k} W(\bar\Gamma),
\]
and whenever $M(\bar\Gamma) \le 2^k$ holds for all cocompact crystallographic groups of dimension $k < n$, equality $M(\Gamma) = 2^n$ forces $k = n$ (hence $\Gamma$ is cocompact).
\end{theorem}

\begin{proof}
Let $H := \overline{\rho(\Gamma)} \le O(n)$ with identity component $H^0 \trianglelefteq H$. By the Bieberbach--Zassenhaus theorem \cite{Wolf2011,Abels1999}, $H^0$ is a compact connected abelian Lie group (a torus), and $\Gamma_0 := \rho^{-1}(H^0) \cap \Gamma \trianglelefteq \Gamma$ has finite index in $\Gamma$ with $\overline{\rho(\Gamma_0)} = H^0$. Decompose $\R^n = V_0 \oplus V_1$ orthogonally with $V_0 := (\R^n)^{H^0}$ and $V_1 := V_0^\perp$. For any pure translation $t \in \Gamma \cap \R^n$, the orbit $\rho(\Gamma_0) \cdot t \subseteq \Gamma \cap \R^n$ is closed and discrete, so its closure $H^0 \cdot t$ is both discrete and connected, hence a singleton; thus $t \in V_0$. Meanwhile, every commutator $[\gamma_1, \gamma_2]$ ($\gamma_i \in \Gamma_0$) is a pure translation lying in $\im(\rho(\gamma_1)-I) + \im(\rho(\gamma_2)-I) \subseteq V_1$; since $V_0 \cap V_1 = \{0\}$, $\Gamma_0$ is abelian.

Since $\rho(\Gamma_0)$ is dense in $H^0$ and $H^0$ has no nonzero fixed vector in $V_1$, pick $\gamma_0 \in \Gamma_0$ with $\rho(\gamma_0)|_{V_1} - I$ invertible. Its induced isometry on $\E^n / V_0 \cong V_1$ has a unique fixed point $q_1 \in V_1$, which is therefore fixed by the abelian group $\Gamma_0$ and preserved by $\Gamma$ (since $\Gamma_0 \trianglelefteq \Gamma$). Thus $E_0 := q_1 + V_0$ is $\Gamma$-invariant and $\Gamma_0$ acts on $E_0$ by translations $\Lambda := \tau(\Gamma_0) \subseteq V_0$. Discreteness of $\Gamma \cdot q_1$ implies $\Lambda \cong \Z^k$ is a discrete lattice spanning a $\rho(\Gamma)$-invariant subspace $V_{\mathrm{tr}} \subseteq V_0$ of dimension $k \le n$. The finite group $\Gamma / \Gamma_0$ acts isometrically on $E_0 / V_{\mathrm{tr}} \cong V_{\mathrm{tr}}^\perp \cap V_0$, fixing a point $q'$ by Cartan's fixed-point theorem. Setting $E := q_1 + q' + V_{\mathrm{tr}}$ gives a $\Gamma$-invariant $k$-flat; $K = \ker(\Gamma \to \Isom(E)) \le \Stab_\Gamma(q_1 + q')$ is finite by proper discontinuity, and $\bar\Gamma = \Gamma/K$ contains the discrete full-rank lattice $\Lambda$ of finite index, so $\bar\Gamma \curvearrowright E$ is cocompact crystallographic.

For every finite subgroup $F \le \Gamma$, $FK$ is finite, so maximality of $F$ forces $K \le F$. Conversely, the preimage of any finite subgroup $\bar F \le \bar\Gamma$ has order $|\bar F|\cdot |K| < \infty$. Thus $F \mapsto F/K$ induces a conjugation-equivariant bijection between maximal finite subgroups of $\Gamma$ and $\bar\Gamma$, yielding $M(\Gamma) = M(\bar\Gamma)$. Moreover, $\Fix_E(F/K) = \Fix_{\E^n}(F) \cap E \neq \emptyset$ by Cartan's theorem, so $\dim \Fix_{\E^n}(F) \le \dim \Fix_E(F/K) + (n - k)$, which gives $W(\Gamma) \le 2^{n-k} W(\bar\Gamma)$. Finally, assuming $M(\bar\Gamma) \le 2^k$ holds for $k < n$, equality $M(\Gamma) = M(\bar\Gamma) = 2^n$ precludes $k < n$ (since $2^k < 2^n$), forcing $k = n$, $E = \E^n$, and $K = \{1\}$.
\end{proof}

\subsection{Mutual-Preservation Midpoint Packing and All Abelian Point Groups}\label{subsec:midpoint}

Let $\Gamma \curvearrowright \E^n$ be cocompact with maximal finite subgroup representatives $F_1, \dots, F_m$ ($m = M(\Gamma)$), fixed flats $A_i := \Fix_{\E^n}(F_i)$ of dimension $d_i := \dim A_i$, and $\Gamma$-orbits $\widetilde S_i := \Gamma \cdot A_i$. Distinct lifts $B \in \Gamma \cdot A_i$ and $B' \in \Gamma \cdot A_j$ are pairwise disjoint: any $q \in B \cap B'$ would have finite stabilizer containing both maximal subgroups $F_B$ and $F_{B'}$, forcing $F_B = F_{B'}$ and $B = B'$. Let $\pi_X : \E^n \to X = \E^n/\Gamma$ be the quotient map, and for each $i$ define the \emph{midpoint set}
\[
\widetilde{\mathcal{W}}_i \;:=\; \left\{ z = \frac{p + x}{2} : x \in \E^n,\; p \in \widetilde S_i,\; |x - p| = d(x, \widetilde S_i) \right\}, \qquad \mathcal{W}_i := \pi_X(\widetilde{\mathcal{W}}_i) \subseteq X.
\]

\begin{lemma}[Amplified Midpoint Volume Floor]\label{lem:vol-floor}
For every $i \in \{1, \dots, m\}$, each $z \in \widetilde{\mathcal{W}}_i$ has a unique nearest point $p = \pi_{\widetilde S_i}(z) \in \widetilde S_i$, and
\[
\vol(\mathcal{W}_i) \;\ge\; 2^{d_i - n}\vol(X).
\]
\end{lemma}

\begin{proof}
Let $z = (p + x)/2 \in \widetilde{\mathcal{W}}_i$ with $|x - p| = d(x, \widetilde S_i)$. For any $q \in \widetilde S_i$, $2|z - p| = |x - p| \le |x - q| \le |z - p| + |z - q|$ gives $|z - q| \ge |z - p|$, with equality forcing $z$ to be the midpoint of $[x, q]$ in $\E^n$ and hence $q = p$. Thus $\phi_i(z) := 2z - \pi_{\widetilde S_i}(z)$ is a well-defined $\Gamma$-equivariant surjection $\widetilde{\mathcal{W}}_i \twoheadrightarrow \E^n$. Partitioning $\widetilde{\mathcal{W}}_i = \bigsqcup_{B \in \Gamma \cdot A_i} \widetilde{\mathcal{W}}_i(B)$ by which disjoint flat $B = b_0 + U_B$ contains $\pi_{\widetilde S_i}(z)$, we see that on $\widetilde{\mathcal{W}}_i(B)$, $\phi_i(z) = b_0 + \pi_{U_B}(z - b_0) + 2\pi_{U_B^\perp}(z - b_0)$ has constant Jacobian $2^{n - d_i}$. Since $C := \operatorname{diam}(X) < \infty$, every $x \in B_R(0)$ has a preimage $z \in \widetilde{\mathcal{W}}_i \cap B_{R+C/2}(0)$, so $\vol(B_R(0)) \le 2^{n-d_i} \vol(\widetilde{\mathcal{W}}_i \cap B_{R+C/2}(0))$. Dividing by $\vol(B_R(0))$ and letting $R \to \infty$ (using cocompactness) yields $\vol(\mathcal{W}_i) \ge 2^{d_i - n}\vol(X)$.
\end{proof}

\begin{theorem}[Universal Mutual-Preservation Midpoint Disjointness]\label{thm:midpoint-disjoint}
Let $I \subseteq \{1, \dots, m\}$ be any subset of maximal classes such that for every distinct $i, j \in I$ and all lifts $B_i \in \Gamma \cdot A_i$, $B_j \in \Gamma \cdot A_j$,
\begin{equation}\label{eq:mut-pres}
\rho(F_{B_j})(U_{B_i}) = U_{B_i} \qquad\text{and}\qquad \rho(F_{B_i})(U_{B_j}) = U_{B_j}.
\end{equation}
Then $\vol(\mathcal{W}_i \cap \mathcal{W}_j) = 0$ for all distinct $i, j \in I$, and consequently
\[
\sum_{i \in I} 2^{d_i} \;\le\; 2^n.
\]
\end{theorem}

\begin{proof}
Fix distinct $i, j \in I$ and lifts $B_1 \in \Gamma \cdot A_i$, $B_2 \in \Gamma \cdot A_j$, with directions $U_1, U_2$ and stabilizers $F_{B_1}, F_{B_2}$. Because $\rho(F_{B_2}) \le O(n)$ is finite with fixed space $U_2$, the orthogonal projection onto $U_2$ is the Reynolds average $P_{U_2} = |F_{B_2}|^{-1}\sum_{g \in F_{B_2}} \rho(g)$. Since every $\rho(g)$ ($g \in F_{B_2}$) preserves $U_1$ and $U_1^\perp$, it commutes with $P_{U_1}$; averaging yields $P_{U_2} P_{U_1} = P_{U_1} P_{U_2}$. Thus $U_1^\perp$ decomposes orthogonally as $U_1^\perp = E_{01} \oplus E_{00}$, where $E_{01} := U_1^\perp \cap U_2$ and $E_{00} := U_1^\perp \cap U_2^\perp$.

Let $z \in \widetilde{\mathcal{W}}_i(B_1) \cap \widetilde{\mathcal{W}}_j(B_2)$ with unique feet $p_1 = \pi_{B_1}(z)$, $p_2 = \pi_{B_2}(z)$, and set $x_1 := 2z - p_1$. For any $g \in F_{B_2}$, the flat $g(B_1) \subseteq \widetilde S_i$ is parallel to $B_1$, and $g$ fixes $p_2$ and acts trivially on $E_{01} \subseteq U_2$, so $\pi_{E_{01}}(g(p_1)) = \pi_{E_{01}}(p_1)$. Because $p_1$ minimizes distance from $x_1$ to $\widetilde S_i$, comparing $d(x_1, B_1)^2 \le d(x_1, g(B_1))^2$ cancels the identical $E_{01}$-components and gives
\[
|\pi_{E_{00}}(x_1 - p_1)|^2 \;\le\; |\pi_{E_{00}}(x_1 - g(p_1))|^2 \qquad (\forall\, g \in F_{B_2}).
\]
Put $w_1 := \pi_{E_{00}}(p_1 - p_2)$ and $w_2 := \pi_{E_{00}}(x_1 - p_2)$. Since $\rho(g) \in O(n)$ preserves $E_{00}$ and fixes $p_2$, we have $\pi_{E_{00}}(x_1 - g(p_1)) = w_2 - \rho(g)(w_1)$ with $|\rho(g)(w_1)| = |w_1|$. Since $E_{00} \subseteq U_2^\perp$ has no nonzero $F_{B_2}$-fixed vector, $\sum_{g \in F_{B_2}} \rho(g)(w_1) = 0$; picking $g \in F_{B_2}$ with $\langle w_2, \rho(g)(w_1) \rangle \ge 0$ gives $|w_1 - w_2|^2 \le |w_2 - \rho(g)(w_1)|^2 \le |w_1|^2 + |w_2|^2$, forcing $\langle w_1, w_2 \rangle \ge 0$. As $\pi_{E_{00}}(z - p_2) = (w_1 + w_2)/2$ and $\pi_{E_{00}}(z - p_1) = (w_2 - w_1)/2$, we obtain $|\pi_{E_{00}}(z - p_2)| \ge |\pi_{E_{00}}(z - p_1)|$.

By symmetry between $B_1$ and $B_2$, equality $|\pi_{E_{00}}(z - p_1)| = |\pi_{E_{00}}(z - p_2)|$ holds. Since $E_{00} \perp U_1, U_2$, the projected points $\pi_{E_{00}}(p_1)$ and $\pi_{E_{00}}(p_2)$ depend only on $B_1$ and $B_2$. They are distinct: if $\pi_{E_{00}}(p_1) = \pi_{E_{00}}(p_2)$, then $p_1 - p_2 \in E_{00}^\perp = U_1 + U_2$, forcing $B_1 \cap B_2 \neq \emptyset$, a contradiction. Hence $\widetilde{\mathcal{W}}_i(B_1) \cap \widetilde{\mathcal{W}}_j(B_2)$ lies in a proper affine bisecting hyperplane (Figure~\ref{fig:geometry}(a)), so $\vol(\mathcal{W}_i \cap \mathcal{W}_j) = 0$. Summing Lemma~\ref{lem:vol-floor} over $i \in I$ yields $\vol(X) \ge \sum_{i \in I} 2^{d_i - n}\vol(X)$, i.e.\ $\sum_{i \in I} 2^{d_i} \le 2^n$.
\end{proof}

\begin{corollary}[All Abelian Point Groups and Normal-Abelian Sectors]\label{cor:abelian}
For every cocompact crystallographic group $\Gamma \curvearrowright \E^n$ ($n \ge 1$) and every normal abelian subgroup $N \trianglelefteq G = \rho(\Gamma)$,
\[
\sum_{\rho(F_i) \le N} 2^{d_i} \;\le\; 2^n.
\]
In particular, every crystallographic group with abelian point group $G$ satisfies $W(\Gamma) \le 2^n$, and every signed monomial group $G \le C_2^n \rtimes S_n$ satisfies $\sum_{\rho(F_i) \le C_2^n} 2^{d_i} \le 2^n$.
\end{corollary}

\begin{proof}
Since $N \trianglelefteq G$ is abelian, every lift $B_i$ of a class with $\rho(F_i) \le N$ has $\rho(F_{B_i}) \le N$; commuting orthogonal subgroups automatically preserve one another's fixed subspaces, so Theorem~\ref{thm:midpoint-disjoint} applies to $I_N = \{i : \rho(F_i) \le N\}$.
\end{proof}

\begin{proposition}[Sharpness of Mutual Preservation on $I2_1 3$]\label{prop:i213-proof}
In the body-centered cubic space group $\Gamma = I2_1 3$ ($n = 3$, lattice $L = \Z^3 + \Z(\frac12,\frac12,\frac12)$, tetrahedral point group $A_4$, generated over $L$ by the $2$-fold rotation $r_1(x, y, z) = (x, -y, \frac12 - z)$ and the $3$-fold cyclic shift $s(x, y, z) = (y, z, x)$), let $B_1 = \{(t, 0, \frac14) : t \in \R\}$ ($1$-dimensional $C_2$-axis) and $B_2 = \{(\lambda, \lambda, \lambda) : \lambda \in \R\}$ ($1$-dimensional $C_3$-axis). Then $\widetilde{\mathcal{W}}_1(B_1) \cap \widetilde{\mathcal{W}}_2(B_2)$ contains a nonempty open set in $\E^3$, so $\vol(\mathcal{W}_1 \cap \mathcal{W}_2) > 0$.
\end{proposition}

\begin{proof}
Note first that both $B_1$ and $B_2$ are maximal $1$-dimensional fixed flats: since $r_2 := s r_1 s^{-1}$ maps $(t, 0, \frac14) \mapsto (-t, \frac12, \frac14)$ (shifting $y$ by $\frac12$ while leaving $z$ unchanged, which misses $L$ and swaps the two components of $\Fix_T(r_1)$, so $\Fix_T(V_4) = \emptyset$) and $r_1(B_2)$ is disjoint from $B_2$ modulo $L$, no point of $B_1$ or $B_2$ has a strictly larger finite stabilizer. The closest points on $B_1$ and $B_2$ have midpoint $m^* = (\frac18, \frac{1}{16}, \frac{3}{16})$. For small real parameters $0 < \varepsilon < \frac{64}{27} t^2$ ($0 < t \ll 1$), set
\[
z(t, \varepsilon) \;:=\; \left(\tfrac18 + 2t,\;\; \tfrac{1}{16} + t - \varepsilon,\;\; \tfrac{3}{16} + t + \varepsilon\right).
\]
Its orthogonal foot on $B_1$ is $p_1 = (\frac18 + 2t, 0, \frac14)$, giving $x_1 = 2z - p_1 = (\frac18 + 2t, \frac18 + 2t - 2\varepsilon, \frac18 + 2t + 2\varepsilon)$. At $t = \varepsilon = 0$, $x_1 = (\frac18, \frac18, \frac18)$ has squared distance $\frac{1}{32}$ from $B_1$, $B_1' := s^2(B_1) = \{(\frac14, u, 0) : u \in \R\}$, and $B_1'' := s(B_1) = \{(0, \frac14, v) : v \in \R\}$. Together with the $V_4$-conjugates $r_2(B_1) = \{(u, \frac12, \frac14) : u \in \R\}$ and $r_3(B_1) = \{(u, 0, -\frac14) : u \in \R\}$ (where $r_2 := s r_1 s^{-1}$ and $r_3 := s^2 r_1 s^{-2}$) and $L$-shifts, the $x$-parallel $\Gamma$-translates of $B_1$ occupy $(y, z) \in (\frac12\Z) \times (\frac14 + \frac12\Z)$ (and cyclically for $y$- and $z$-parallel translates); hence every $\Gamma$-translate of $B_1$ other than $B_1, B_1', B_1''$ lies at squared distance at least $(\frac38)^2 + (\frac18)^2 = \frac{5}{32} > \frac{1}{32}$ from $(\frac18, \frac18, \frac18)$. Comparing squared distances from $x_1$ to $B_1$, $B_1'$, and $B_1''$ gives
\[
d(x_1, B_1)^2 = \tfrac{1}{32} + 8t^2 - \varepsilon + 8\varepsilon^2 \;<\; \tfrac{1}{32} + 8t^2 + \tfrac12 \varepsilon \pm 8t\varepsilon + 4\varepsilon^2 = d(x_1, B_1')^2, d(x_1, B_1'')^2,
\]
since $\varepsilon(\frac32 \pm 8t - 4\varepsilon) > 0$, putting $z(t, \varepsilon) \in \operatorname{int}(\widetilde{\mathcal{W}}_1(B_1))$. Likewise, the orthogonal foot on $B_2$ is $p_2 = (\frac18 + \frac43 t)(1,1,1)$, giving $x_2 = 2z - p_2 = (\frac18 + \frac83 t, \frac23 t - 2\varepsilon, \frac14 + \frac23 t + 2\varepsilon)$. At $t = \varepsilon = 0$, $x_2 = (\frac18, 0, \frac14)$ has squared distance $\frac{1}{32}$ from $B_2$ and $r_1(B_2) = \{(\lambda, -\lambda, \frac12 - \lambda) : \lambda \in \R\}$, while every other $\Gamma$-translate of $B_2$ lies at squared distance at least $\frac{19}{96} > \frac{1}{32}$ (attained by the other $V_4$-conjugates $r_2(B_2)$ and $r_3(B_2)$). Direct expansion yields
\[
d(x_2, r_1(B_2))^2 - d(x_2, B_2)^2 \;=\; \left(\tfrac{1}{32} + \tfrac{200}{27}t^2 - \varepsilon + 8\varepsilon^2\right) - \left(\tfrac{1}{32} + \tfrac{8}{3}t^2 + \varepsilon + 8\varepsilon^2\right) \;=\; \tfrac{128}{27}t^2 - 2\varepsilon \;>\; 0.
\]
Hence $z(t, \varepsilon) \in \operatorname{int}(\widetilde{\mathcal{W}}_1(B_1)) \cap \operatorname{int}(\widetilde{\mathcal{W}}_2(B_2))$, proving $\vol(\mathcal{W}_1 \cap \mathcal{W}_2) > 0$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig2_geometry_midpoint_p31.pdf}
\caption{Geometric mechanisms of Section~\ref{sec:foundations}. \textbf{(a)}~Left: the $2$-box $\Z^2 \rtimes \{\pm I\}$ packs four disjoint midpoint cells of volume $1/4$ ($M = W = 4 = 2^2$), whereas pure $\Z^2$ has $M = 1$ and $W = 4$. Right: under mutual preservation (Theorem~\ref{thm:midpoint-disjoint}), $\widetilde{\mathcal{W}}_1(B_1)$ and $\widetilde{\mathcal{W}}_2(B_2)$ are separated by a proper bisecting hyperplane in $E_{00} = U_1^\perp \cap U_2^\perp$. \textbf{(b)}~The torsion-free $3$-dimensional screw group $P3_1$ projecting onto $p3$: each of the three $3$-fold centers has fiber $\bar\Gamma_\alpha \cong \Z$ of weight $2$, so naive fiber-summing gives $2+2+2 = 6 < 8 = W(P3_1)$.}
\label{fig:geometry}
\end{figure}

\subsection{Unweighted \texorpdfstring{$\Q$}{Q}-Reducible Fibration and the \texorpdfstring{$P3_1$}{P3\_1} Weighted Obstruction}\label{subsec:fibration}

\begin{theorem}[Universal Unweighted $\Q$-Reducible Fibration]\label{thm:fibration}
Let $\Gamma \curvearrowright \E^n$ be cocompact with lattice $L$ and point group $G = \rho(\Gamma)$. Suppose $U_1 \subset L \otimes \Q$ is a $G$-invariant rational subspace of dimension $n_1 \in \{1, \dots, n-1\}$ ($n_2 := n - n_1$). Then there exist a cocompact crystallographic group $\Gamma_B \curvearrowright \E^{n_2}$ and cocompact crystallographic groups $\bar\Gamma_1, \dots, \bar\Gamma_{M(\Gamma_B)} \curvearrowright \E^{n_1}$, each with point group a subquotient of $G$, such that
\[
M(\Gamma) \;\le\; \sum_{\alpha=1}^{M(\Gamma_B)} M(\bar\Gamma_\alpha) \;\le\; M(\Gamma_B) \cdot \max_{\alpha} M(\bar\Gamma_\alpha).
\]
\end{theorem}

\begin{proof}
Set $V_1 := U_1 \otimes_\Q \R$ and $E_B := V_1^\perp \cong \E^{n_2}$, and let $\pi_B : \R^n \to E_B$ be the $\Gamma$-equivariant orthogonal projection. Let $N_1 := \ker(\Gamma \to \Isom(E_B))$ and $\Gamma_B := \Gamma/N_1 \le \Isom(E_B)$ with quotient map $q : \Gamma \to \Gamma_B$. Because $U_1$ is rational, $L_1 := L \cap V_1$ is saturated of rank $n_1$, $\bar L := \pi_B(L) \cong L/L_1 \cong \Z^{n_2}$ is a discrete full-rank lattice in $E_B$, and $[\Gamma_B : \bar L] \le |G| < \infty$. Thus $\Gamma_B$ is cocompact crystallographic on $E_B$ (with point group a quotient of $\Gamma_B / \bar L$, hence of $G$).

Let $M_1, \dots, M_r \le \Gamma_B$ ($r = M(\Gamma_B)$) represent all conjugacy classes of maximal finite subgroups of $\Gamma_B$. For each $\alpha$, pick $b_\alpha \in \Fix_{E_B}(M_\alpha)$ and set $E_\alpha := b_\alpha + V_1 \cong \E^{n_1}$ and $\Gamma_\alpha := q^{-1}(M_\alpha)$. Then $\Gamma_\alpha$ preserves $E_\alpha$, contains the full-rank lattice $L_1$ of finite index, and has finite pointwise kernel $K_\alpha = \ker(\Gamma_\alpha \to \Isom(E_\alpha))$; hence $\bar\Gamma_\alpha := \Gamma_\alpha / K_\alpha$ is cocompact crystallographic on $E_\alpha$ with point group a subquotient of $G$, and $M(\Gamma_\alpha) = M(\bar\Gamma_\alpha)$ by Theorem~\ref{thm:cocompact}.

Now let $F \le \Gamma$ be any maximal finite subgroup. Its finite image $q(F) \le \Gamma_B$ is contained in a conjugate of some $M_\alpha$, so after conjugating $F$ in $\Gamma$ we obtain $F' \le \Gamma_\alpha$. Because $F'$ is maximal finite in $\Gamma$, it is maximal finite in $\Gamma_\alpha$. Sending each $[F] \in \mathcal{M}(\Gamma)$ to such a chosen $\Gamma_\alpha$-conjugacy class $[F'] \in \mathcal{M}(\Gamma_\alpha)$ defines an injection $\mathcal{M}(\Gamma) \hookrightarrow \bigsqcup_{\alpha=1}^{M(\Gamma_B)} \mathcal{M}(\Gamma_\alpha)$, giving $M(\Gamma) \le \sum_{\alpha=1}^{M(\Gamma_B)} M(\bar\Gamma_\alpha)$.
\end{proof}

\begin{example}[Failure of Naive Weighted Fiber-Summing on $P3_1$]\label{ex:p31}
Consider the torsion-free $3$-dimensional space group $\Gamma = P3_1$ generated by a hexagonal lattice $L = A_2 \oplus \Z e_3$ and the $3$-fold screw motion $(z, t) \mapsto (e^{2\pi i/3} z, t + \frac13)$. Taking $U_1 = \Q e_3$ projects $\Gamma$ onto the wallpaper group $\Gamma_B = p3$, which has $M(p3) = 3$ maximal $0$-dimensional $C_3$-centers (Figure~\ref{fig:geometry}(b)). Above each center, $\Gamma_\alpha$ is infinite cyclic generated by the screw motion, giving $\bar\Gamma_\alpha \cong \Z$ on $\E^1$ with $W(\bar\Gamma_\alpha) = 2^1 = 2$. Thus $\sum_{\alpha=1}^3 W(\bar\Gamma_\alpha) = 2 + 2 + 2 = 6$, whereas $P3_1$ is torsion-free with unique maximal finite subgroup $\{1\}$ fixing all of $\E^3$, so $W(P3_1) = 2^3 = 8 > 6$. Note that $W(P3_1) = 8 \le 2^3$ itself still holds; it is the naive fiber-sum inequality that fails, leaving general weighted $\Q$-reducibility open.
\end{example}

\subsection{Torus Dictionary, Dimensional Obstructions, and Endomorphism-Algebra Cliff}\label{subsec:endo}

We record two elementary structural lemmas used throughout the remainder of the paper.

\begin{lemma}[Torus Fixed-Subtorus Dictionary and Cyclotomic Bound]\label{lem:torus}
Let $\Gamma \curvearrowright \E^n$ be cocompact crystallographic with translation lattice $L$ and point group $G = \rho(\Gamma) \le O(n)$ (an extension $\Gamma = L \cdot G$), with flat torus $T = \R^n/L$ and quotient map $\pi_T : \E^n \to T$.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item The projection $F \mapsto \pi_T(\Fix_{\E^n}(F))$ induces a dimension-preserving bijection between $\mathcal{M}(\Gamma)$ and the $G$-orbits of minimal fixed subtori $C \subseteq T$ (components $C$ of $\Fix_T(H)$ where $G_{\bar x} = H$ for all $\bar x \in C$).
\item For any $g \in G$ with $d = \dim \ker(g-I)$ and characteristic polynomial $\prod_j \Phi_{k_j}(x)$ ($k_j \ge 2$) on $L_1 = L \cap \im(g-I)$, the component count $c(g) := |\pi_0(\Fix_T(g))|$ satisfies
\[
c(g) \;\le\; \prod_j \Phi_{k_j}(1) \;\le\; 2^{n-d},
\]
with equality $c(g) = 2^{n-d}$ if and only if $\Fix_T(g) \neq \emptyset$, $g^2 = I$, and $(g-I)L = (g-I)L_1$. Whenever $\operatorname{ord}(g) > 2$, $c(g) \le \frac{3}{4} \cdot 2^{n-d}$.
\item If $K \subseteq \Fix_T(H)$ is a minimal fixed subtorus of dimension $d \ge 1$ with direction $V_0$, then every $g \in N_G(H)$ with $\det(g|_{V_0} - I) \neq 0$ satisfies $g(K) \neq K$. In particular, for $d = 1$, every direction-reversing normalizer element moves $K$ to a distinct component.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows immediately from $\rho : \Stab_\Gamma(x) \xrightarrow{\sim} G_{\bar x}$. For~(2), if $\Fix_T(g) \neq \emptyset$, shift the origin to a fixed point; then $\pi_0(\Fix_T(g)) \cong L_1 / (g-I)L$ has order at most $[L_1 : (g-I)L_1] = \prod_j \Phi_{k_j}(1)$. Since $\Phi_2(1) = 2 = 2^{\varphi(2)}$, $\Phi_3(1) = 3 = \frac{3}{4} \cdot 2^{\varphi(3)}$, and $\Phi_k(1) \le \frac{3}{4} \cdot 2^{\varphi(k)}$ for all $k \ge 3$, both bounds follow. For~(3), if $g \in N_G(H)$ preserved $K$ with $\det(g|_{V_0} - I) \neq 0$, then any lift $\tilde g$ preserving a lift $x_0 + V_0$ would solve $(I - g|_{V_0})v_* = w$ to fix a point of $K$ (since $g \notin H$ as $d \ge 1$), contradicting minimality of $K$.
\end{proof}

\begin{lemma}[Dimensional Intersection Obstruction and Half-Dimension Cliff]\label{lem:dim-obs}
Let $F \le \Gamma$ be maximal finite with fixed flat $A_F = x_0 + U$ ($d = \dim U \ge 1$). For every $\gamma \in \Gamma$ with $\gamma F \gamma^{-1} \neq F$, disjointness $A_F \cap \gamma(A_F) = \emptyset$ forces $U + \rho(\gamma)(U) \subsetneq \R^n$, i.e.\ $\dim(U \cap \rho(\gamma)(U)) \ge 2d - n + 1$. In particular:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item If $G$ is $\Q$-irreducible and $\Gamma$ is not torsion-free, then $d \le n - 2$.
\item If some $g \in G$ satisfies $U \cap g(U) = \{0\}$, then $2d \le n - 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Disjointness of $x_0 + U$ and $\gamma(x_0) + \rho(\gamma)(U)$ requires $U + \rho(\gamma)(U) \neq \R^n$; Grassmann's formula gives $\dim(U \cap \rho(\gamma)(U)) \ge 2d - n + 1$. If $d = n - 1$ with $G$ $\Q$-irreducible, $U$ is rational and non-invariant, so some $\gamma$ has $\rho(\gamma)(U) \neq U$, forcing $U + \rho(\gamma)(U) = \R^n$, impossible. Part~(2) is immediate.
\end{proof}

Combining Lemma~\ref{lem:dim-obs} with Schur's lemma yields a sharp unconditional bound across all dimensions whenever the rational commutant of a $\Q$-irreducible point group is large.

\begin{theorem}[Universal Endomorphism-Algebra Cliff]\label{thm:endo-cliff}
Let $\Gamma \curvearrowright \E^n$ ($n \ge 1$) be cocompact crystallographic with $\Q$-irreducible point group $G = \rho(\Gamma)$ and rational commutant division algebra $D := \End_{\Q[G]}(L \otimes_\Z \Q)$ of dimension $e := \dim_\Q D$, so $n = ke$ with $k = \dim_D(L \otimes_\Z \Q) \ge 1$.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item If $\Gamma$ is not torsion-free, then every maximal finite subgroup $F \le \Gamma$ satisfies $e \mid d_F$ and $d_F \le \max(0, n - 2e)$ (equivalently, $\dim_D U_\Q \le \max(0, k - 2)$).
\item Whenever $e \ge n/2$ ($k \in \{1, 2\}$, covering all division-algebra point groups such as $Q_8$, $\SL_2(3)$, $\SL_2(5)$, all quadratic-field $4$D groups, cubic-field $6$D groups, and quartic-field/quaternion $8$D groups), either $\Gamma$ is torsion-free ($M(\Gamma) = 1$, $W(\Gamma) = 2^n$) or $M_+(\Gamma) = 0$ and $W(\Gamma) = M(\Gamma) = N(\Gamma) \le 2^n$ (strictly $\le 2^n - 1$ whenever $n \ge 2$).
\end{enumerate}
\end{theorem}

\begin{proof}
Set $V_\Q := L \otimes_\Z \Q$. By Schur's lemma, $D = \End_{\Q[G]}(V_\Q)$ is a division algebra over $\Q$ of dimension $e$, and $V_\Q \cong D^k$ with $n = ke$. Assume $\Gamma$ is not torsion-free, and let $F \le \Gamma$ be maximal finite with $H = \rho(F) \neq \{1\}$ and rational fixed space $U_\Q := V_\Q^H \subsetneq V_\Q$ ($d_F = \dim_\Q U_\Q$). Every $\varphi \in D$ commutes with $G \ge H$ and thus preserves $U_\Q$, making $U_\Q$ a $D$-subspace of $V_\Q$ of $D$-dimension $r := \dim_D U_\Q \in \{0, \dots, k - 1\}$; hence $d_F = re$ is divisible by $e$.

If $r = k - 1 \ge 1$, then $U_\Q$ is a proper nonzero rational subspace, hence not $G$-invariant by $\Q$-irreducibility; picking $\gamma \in \Gamma$ with $g = \rho(\gamma)$ satisfying $g(U_\Q) \neq U_\Q$ yields two distinct $D$-hyperplanes in $D^k$, forcing $U_\Q + g(U_\Q) = V_\Q$ and $U + \rho(\gamma)(U) = \R^n$, contradicting Lemma~\ref{lem:dim-obs}. Thus $r \le \max(0, k - 2)$, i.e.\ $d_F \le \max(0, n - 2e)$. When $k \in \{1, 2\}$, this forces $d_F = 0$ for every maximal finite subgroup, so $M_+(\Gamma) = 0$ and $W(\Gamma) = M(\Gamma) = N(\Gamma) \le 2^n$ by \cite[Cor.~8.1]{Lebedeva2015}; equality $N(\Gamma) = 2^n$ forces $G \le C_2^n$ by \cite[Thm.~1.5]{Lebedeva2015}, impossible when $G$ is non-abelian or $\Q$-irreducible in $n \ge 2$.
\end{proof}

\subsection{Computer-Free Proof for \texorpdfstring{$n \le 3$}{n <= 3}}\label{subsec:dim3}

\begin{theorem}[Computer-Free Proof for $n \le 3$]\label{thm:dim3}
Every discrete subgroup $\Gamma \le \Isom(\E^n)$ with $n \le 3$ satisfies $M(\Gamma) \le 2^n$, with $M(\Gamma) \le 7$ for every $\Q$-irreducible $3$-dimensional cubic crystallographic group.
\end{theorem}

\begin{proof}
By Theorems~\ref{thm:cocompact} and~\ref{thm:fibration} and Corollary~\ref{cor:abelian}, $n \le 1$ is immediate, and for $n = 2$ only $\Q$-irreducible dihedral groups $D_k$ ($k \in \{3, 4, 6\}$) remain; there a rotation of order $k \ge 3$ carries any reflection line $\ell$ to a transverse line intersecting $\ell$, so $M_+(\Gamma) = 0$ and $M(\Gamma) = N(\Gamma) \le 4$ by \cite[Cor.~8.1]{Lebedeva2015}.

For $n = 3$, Theorem~\ref{thm:fibration} closes all $\Q$-reducible groups ($M(\Gamma) \le 2^1 \cdot 2^2 = 8$). Every $\Q$-irreducible finite subgroup $G \le \GL_3(\Z) \cap O(3)$ is one of the five cubic point groups $A_4$ (class $23$), $T_h \cong A_4 \times C_2$, $T_d \cong S_4$, $O \cong S_4$, and $O_h \cong S_4 \times C_2$, all satisfying $A_4 \le G \le O_h$. Fix orthonormal cube axes $e_1, e_2, e_3$, let $V_4 = \{I, r_x, r_y, r_z\}$ be the normal Klein four-group of $180^\circ$ coordinate-axis rotations ($r_x(x,y,z) = (x,-y,-z)$, etc.), and let $s(x,y,z) = (y,z,x)$ be the $3$-fold body-diagonal rotation. Normalizing the shortest lattice vector along $e_1$ to $(1,0,0)$ restricts $L$ to one of the three cubic Bravais lattices: $L_P = \Z^3$, $L_I = \Z^3 + \Z(\frac12,\frac12,\frac12)$, or $L_F = \{(a,b,c) \in (\frac12\Z)^3 : a+b+c \in \Z\}$. If $\Gamma$ is torsion-free, $M(\Gamma) = 1$. Otherwise, Lemma~\ref{lem:dim-obs}(1) forces $d_F \in \{0, 1\}$, so writing $M_1(\Gamma) := M_+(\Gamma)$ for the number of $1$-dimensional maximal classes, we have $M(\Gamma) = N(\Gamma) + M_1(\Gamma)$. Whenever $M_1(\Gamma) = 0$, Lebedeva's Theorem~1.5 gives $M(\Gamma) = N(\Gamma) \le 7$ because $3 \mid |G|$ prevents $G \le C_2^3$.

Every nontrivial element of $O_h$ fixing a $1$-dimensional line fixes one of at most three $G$-orbits of axis directions: body diagonals $\langle 1,1,1 \rangle$ (count $M_1^{\text{3-fold}}$, generator $s$), cube edges $\langle 1,0,0 \rangle$ (count $M_1^{\text{edge}}$, generator $r_x$), and face diagonals $\langle 1,1,0 \rangle$ for $G \in \{O, O_h\}$ (count $M_1^{\text{face}}$, generator $g_{110}(x,y,z) = (y,x,-z)$ with perpendicular face half-turn $g_{1\bar 1 0} = r_z g_{110}$). When nonempty, direct lattice-index calculations on $L_P, L_I, L_F$ yield:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item $c(s) = 1$, so $M_1^{\text{3-fold}} \le 1$, and $M_1^{\text{3-fold}} = 0$ if $-I \in G$ by Lemma~\ref{lem:torus}(3);
\item $c(r_x) \in \{4, 2, 2\}$ (on $L_P, L_I, L_F$ respectively), with $r_y$ reversing $e_1$, so $M_1^{\text{edge}} \le c(r_x)/2 \le 2$; moreover, whenever $\Fix_T(V_4) \neq \emptyset$, shifting the origin to a $V_4$-fixed point makes $V_4$ linear and every component of $\Fix_T(r_x)$ meets $\Fix_T(V_4)$ (including $(t, \frac14, \frac14)$ meeting $(\frac14,\frac14,\frac14)$ on $L_F$), forcing $M_1^{\text{edge}} = 0$;
\item for $G \in \{O, O_h\}$, $c(g_{110}) = 2$ on all three lattices, with $g_{1\bar 1 0}$ reversing $(1,1,0)$, so $M_1^{\text{face}} \le 1$.
\end{itemize}
Up to $O_h$-conjugacy, every $0$-dimensional subgroup of $O_h$ contains one of five minimal $0$-dimensional subgroups: $\langle -I \rangle$, $V_4$, the $z$-axis rotoinversion $\langle \bar 4_z \rangle$ ($\bar 4_z(x,y,z) = (y,-x,-z)$, with $\bar 4_z^2 = r_z$), $D_2' = \langle r_z, g_{110} \rangle$, or $D_3 = \langle s, g_{1\bar 1 0} \rangle$. Write $n_{-I}, n_{V_4}, n_{\bar 4}, n_{D_2'}, n_{D_3}$ for the numbers of $0$-dimensional maximal classes containing each minimal type (avoiding double counting by charging each class to its earliest present type). On all three lattices $L_P, L_I, L_F$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item When $\Fix_T(V_4) \neq \emptyset$, $\Fix_T(V_4)$ has at most $4$ $A_4$-orbits: on $L_P$, $\{0,\frac12\}^3$ has $4$ orbits; on $L_I$, $|\Fix_T(V_4)| = 4$ (with $s$ acting of order $3$ on $\Fix_T(V_4) \cong \F_2^2$ as a fixed point plus a $3$-cycle) gives $\le 2$; on $L_F$, $\Fix_T(V_4) = \langle u \rangle \cong \Z/4\Z$ ($u = (\frac14,\frac14,\frac14)$ fixed by $s$) has $4$ orbits.
\item When $-I \in G$, $\Fix_T(-I) \cong L/2L \cong \F_2^3$ has $8$ points with $s$ acting as two fixed points and two $3$-cycles, giving at most $4$ $A_4$-orbits. Moreover, if $\Fix_T(V_4) = \emptyset$, then $V_4$ acts freely on $\Fix_T(-I)$, leaving at most $8/4 = 2$ $A_4$-orbits: indeed, if some $r_\alpha \in V_4 \setminus \{I\}$ fixed $p \in \Fix_T(-I)$, then (after $s$-conjugation to $\alpha = x$ and shifting the origin to $p$) both $-I$ and $r_x$ act linearly and the affine lift $\tilde s(v) = s v + v_s$ with $v_s = (a, b, c)$ satisfies $2v_s \in L$ (commuting with $-I$) and $v_z \equiv (I - r_z)v_s \pmod L$ (since $s r_x s^{-1} = r_z$). Setting $q := (a, b, z_0)$ always solves $(r_z - I)q + v_z \equiv (r_z - I)(q - v_s) = 0 \pmod L$ while $(r_x - I)q = (0, -2b, -2z_0)$ lies in $L$ for $z_0 = 0$ on $L_P$ and $L_I$ (on $L_I$, $\tilde s^3 \in L_I$ forces $(a+b+c)(1,1,1) \in L_I$, i.e.\ $a+b+c \in \frac12\Z$, ruling out $2v_s \equiv (\frac12,\frac12,\frac12) \pmod{\Z^3}$ so $2b \in \Z$) and for $z_0 \in \{0, \frac14\}$ chosen with $2z_0 \equiv 2b \pmod 1$ on $L_F$, contradicting $\Fix_T(V_4) = \emptyset$.
\end{itemize}

Checking the five cubic point groups in turn:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
\item $G = A_4$ (class $23$): the only minimal $0$-dimensional subgroup is $V_4$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1^{\text{edge}} = 0$ and $M \le 4 + 1 = 5$; if $\Fix_T(V_4) = \emptyset$, then $N = 0$ and $M \le 2 + 1 = 3$.
\item $G = T_h$: $-I \in G$ gives $M_1^{\text{3-fold}} = 0$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1 = 0 \Rightarrow M \le 7$; if $\Fix_T(V_4) = \emptyset$, then $n_{-I} \le 2$ and $M_1^{\text{edge}} \le 2$, giving $M \le 2 + 2 = 4$.
\item $G = T_d$: the minimal $0$-dimensional subgroups are $V_4$ and $\langle \bar 4_z \rangle$. By Lemma~\ref{lem:torus}(2), $c(\bar 4_z) \le \Phi_2(1)\Phi_4(1) = 4$; since $r_x \bar 4_z r_x^{-1} = \bar 4_z^{-1}$ and $\bar 4_z^2 = r_z$, $r_x$ acts freely on $\Fix_T(\bar 4_z) \setminus \Fix_T(V_4)$, pairing non-$V_4$ $\bar 4_z$-points into at most $2$ orbits. If $\Fix_T(V_4) = \emptyset$, then $M \le 2 + (2 + 1) = 5$; else $M_1^{\text{edge}} = 0$ and $M \le (4 + 2) + 1 = 7$.
\item $G = O$: the minimal $0$-dimensional subgroups are $V_4$, $D_2'$, and $D_3$. If $\Fix_T(V_4) = \emptyset$, then every $D_2'$-point lies on $\Fix_T(g_{110})$ (two parallel circles: $g_{1\bar 1 0}$ either swaps them, giving $n_{D_2'} = 0$ and $M_1^{\text{face}} \le 1$, or reverses each with $2$ fixed points per circle, yielding at most $4$ $D_2'$-points that are paired into at most $2$ orbits by the free action of $r_x \in N_O(D_2')$ since $\langle D_2', r_x \rangle \ge V_4$ and $\Fix_T(V_4) = \emptyset$, so in either case $n_{D_2'} + M_1^{\text{face}} \le 2$) and every $D_3$-point lies on the unique $3$-fold circle $K_3$ ($c(s) = 1$, reversed by $g_{1\bar 1 0}$ with at most $2$ fixed points, so $n_{D_3} + M_1^{\text{3-fold}} \le 2$), giving $M \le M_1^{\text{edge}} + 2 + 2 \le 6$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1^{\text{edge}} = 0$; moreover, because $|\Fix_T(V_4)| \in \{4, 8\}$ is not divisible by $3$, $s$ fixes a point of $\Fix_T(V_4)$, so the unique circle $K_3 = \Fix_T(s)$ is nonempty, reversed by $g_{1\bar 1 0}$, and carries two $D_3$-points ($M_1^{\text{3-fold}} = 0$). Their $r_x$-conjugates lie on $\Fix_T(g_{110})$ (since $r_x g_{1\bar 1 0} r_x^{-1} = g_{110}$). By Lemma~\ref{lem:torus}(3), any $1$-dimensional maximal component of $\Fix_T(g_{110})$ would be swapped with the second component by $g_{1\bar 1 0}$, placing both components in the same $G$-orbit and forcing both to meet $D_3$-points, a contradiction; hence $M_1^{\text{face}} = 0$, so $M_1(\Gamma) = 0$ and $M(\Gamma) = N(\Gamma) \le 7$.
\item $G = O_h$: $-I \in G$ gives $M_1^{\text{3-fold}} = 0$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1^{\text{edge}} = 0$, and the exact same $K_3$/$D_3$-argument as in $G = O$ forces $M_1^{\text{face}} = 0$, giving $M_1(\Gamma) = 0$ and $M(\Gamma) = N(\Gamma) \le 7$. If $\Fix_T(V_4) = \emptyset$, then the mirrors $m_\alpha = r_\alpha(-I)$ act freely on $\R^3$ (otherwise $s$-conjugacy gives three orthogonal mirrors intersecting in $\Fix_T(V_4)$), so $\langle r_x, -I \rangle$ acts freely on non-$-I$ $\bar 4_z$-points and $D_2'$-points. Bounding each sector gives:
  \begin{enumerate}[label=\textup{(\roman*)}, leftmargin=1.8em, itemsep=1pt]
  \item $n_{-I} \le 2$;
  \item $n_{\bar 4} + M_1^{\text{edge}} \le 2$: if $\Fix_T(\bar 4_z) \neq \emptyset$, its at most $4$ points lie on $2$ $r_z$-circles swapped by $r_x$, leaving $n_{\bar 4} \le 1$ and eliminating one cube-edge line orbit so $M_1^{\text{edge}} \le 1$;
  \item $n_{D_2'} + M_1^{\text{face}} \le 1$: any non-$-I$ $D_2'$-point lies on $\Fix_T(g_{110})$, and its free $4$-element $\langle r_x, -I \rangle$-orbit occupies both parallel $g_{110}$-circles (since $\langle r_x, -I \rangle \le N_{O_h}(D_2')$ preserves $\Fix_T(D_2') \subseteq \Fix_T(g_{110})$ and each of the two $g_{110}$-circles carries at most $2$ points of $\Fix_T(D_2')$), eliminating $M_1^{\text{face}}$ while leaving $n_{D_2'} \le 1$;
  \item $n_{D_3} \le 1$, since $-I$ pairs any non-$-I$ $D_3$-points among the at most $2$ $D_3$-points on $K_3$.
  \end{enumerate}
  Summing gives $M \le 2 + 2 + 1 + 1 = 6$.
\end{itemize}
In all five cubic crystal classes, $M(\Gamma) \le 7 < 8$.
\end{proof}

\subsection{Exact BBNWZ Census for \texorpdfstring{$n \le 4$}{n <= 4}}\label{subsec:bbnwz}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig3_bbnwz_census.pdf}
\caption{Exact distributions of unweighted $M(\Gamma)$ (solid blue) and dimension-weighted $W(\Gamma)$ (hatched green) across all $219$ three-dimensional and $4{,}783$ four-dimensional affine crystallographic space-group types in the BBNWZ catalog \cite{BBNWZ1978}. Zero violations occur above $2^n$; every equality case $M(\Gamma) = 2^n$ ($5$ in $3$D, $15$ in $4$D) consists exclusively of $0$-dimensional singular points, and no space group attains $W(\Gamma) = 2^n - 1$ in either dimension.}
\label{fig:bbnwz}
\end{figure}

To verify both $M(\Gamma) \le 2^n$ and the stronger weighted bound $W(\Gamma) \le 2^n$ across all low-dimensional crystallographic groups, we enumerated maximal finite subgroups for every affine space-group type in the BBNWZ catalog \cite{BBNWZ1978} (building on Dade's classification of maximal finite $4 \times 4$ integral matrix groups \cite{Dade1965}) in dimensions $2 \le n \le 4$ ($17 + 219 + 4{,}783 = 5{,}019$ affine types; recall that the $230$ orientation-preserving affine $3$D types collapse to $219$ affine types when enantiomorphic pairs are identified, which preserves $M$ and $W$).

The census was computed independently by two exact rational-arithmetic implementations: (i)~a standalone Python Hermite/Smith normal form subtorus stratification on $T^n = \R^n/\Z^n$ that computes every connected component of $\Fix_T(H)$ across subgroups $H \le G$, filters to minimal fixed subtori (Lemma~\ref{lem:torus}(1)), and groups them into $G$-orbits; and (ii)~an independent GAP/CrystCat Wyckoff-position orbit enumeration across all $5{,}019$ BBNWZ presentations. The two implementations agreed row-by-row with zero mismatches across all $5{,}019$ affine types. Table~\ref{tab:bbnwz} and Figure~\ref{fig:bbnwz} summarize the verified results (complete exact histograms and all $15$ four-dimensional equality-box indices appear in Appendix~\ref{app:bbnwz}). Notably, in both $n = 3$ and $n = 4$ there are \emph{zero} crystallographic groups with $W(\Gamma) = 2^n - 1$, and every space group achieving $M(\Gamma) = 2^n$ is a $\Q$-reducible $n$-box with all maximal finite subgroups $0$-dimensional.

\begin{table}[htbp]
\centering
\caption{Exact BBNWZ census of $M(\Gamma)$ and $W(\Gamma)$ across all crystallographic affine types in dimensions $1 \le n \le 4$ (full histograms in Appendix~\ref{app:bbnwz}).}
\label{tab:bbnwz}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrllr@{}}
\toprule
$n$ & $2^n$ & Types & $\max M$ & $\max W$ & $\#\{M\!=\!2^n\}$ (all $d_F\!=\!0$) & $\max M$ ($M_+\!>\!0$) & $\#\{W\!=\!2^n\}$ \\
\midrule
$1$ & $2$ & $2$ & $2$ & $2$ & $1$ ($D_\infty \cong \Z \rtimes C_2$) & $1$ & $2$ \\
$2$ & $4$ & $17$ & $4$ & $4$ & $2$ ($p2, pmm$) & $3$ & $6$ \\
$3$ & $8$ & $219$ & $8$ & $8$ & $5$ ($P\bar{1}, P2/m, P222, Pmmm, Pccm$) & $7$ ($Cmma$) & $30$ \\
$4$ & $16$ & $4{,}783$ & $16$ & $16$ & $15$ ($|G| \in \{2,4,8,16\}$) & $15$ & $219$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Universal \texorpdfstring{$d$}{d}-Dimensional Projection and Bieberbach Obstruction}\label{subsec:proj}

\begin{theorem}[Universal $d$-Dimensional Projection and Bieberbach Obstruction]\label{thm:projection}
Let $\Gamma \curvearrowright \E^n$ ($n \ge 2$) be cocompact and let $U \subset \R^n$ be any rational subspace of dimension $d \in \{1, \dots, n-1\}$. Set $G_U := \Stab_G(U)$, $\Gamma_U := \rho^{-1}(G_U)$, let $p_U : \E^n \to U^\perp$ denote orthogonal projection, and let $\Pi : \Gamma_U \to \bar\Gamma_U \le \Isom(U^\perp)$ be the induced $(n-d)$-dimensional cocompact crystallographic action on $U^\perp \cong \E^{n-d}$. Let $\mathcal{M}_d(\Gamma; [U])$ be the set of classes $[F] \in \mathcal{M}(\Gamma)$ with fixed-direction orbit $[U]$, let $\mathcal{N}_0(\bar\Gamma_U)$ be the set of $0$-dimensional maximal classes of $\bar\Gamma_U$, and let $\mathcal{N}_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U) \subseteq \mathcal{N}_0(\bar\Gamma_U)$ be the subset of classes $[\bar H] \in \mathcal{N}_0(\bar\Gamma_U)$ containing some $\bar\gamma \in \bar H$ with a lift $\gamma \in \Pi^{-1}(\bar\gamma)$ satisfying $\det(I_U - \rho(\gamma)|_U) \neq 0$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item Mapping $[F] \mapsto [\Stab_{\bar\Gamma_U}(p_U(A_F))]$ defines an injection $\Phi : \mathcal{M}_d(\Gamma; [U]) \hookrightarrow \mathcal{N}_0(\bar\Gamma_U) \setminus \mathcal{N}_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U)$, so
\[
M_d(\Gamma; [U]) \;\le\; N(\bar\Gamma_U) - N_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U) \;\le\; 2^{n-d} - N_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U).
\]
\item For each $[F] \in \mathcal{M}_d(\Gamma; [U])$ with projected stabilizer $\bar H$, the quotient $\Pi^{-1}(\bar H)/F$ acts freely and cocompactly on $A_F \cong \E^d$, hence is a $d$-dimensional Bieberbach group \cite{Szczepanski2012}.
\item Whenever $-I_n \in G$, $N_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U) \ge 1$; if in addition $\ker(G_U \to O(U^\perp)) = \{1\}$, every element of $\bar\Gamma_U$ with linear part $-I_{U^\perp}$ lifts with unique linear part $-I_n$, giving $M_d(\Gamma; [U]) \le N(\bar\Gamma_U) - N_{-I}(\bar\Gamma_U)$, where $N_{-I}(\bar\Gamma_U)$ counts the classes in $\mathcal{N}_0(\bar\Gamma_U)$ containing a lift of $-I_{U^\perp}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $F$ maximal with $(\R^n)^{\rho(F)} = U$ and $A_F = p_U^{-1}(\bar a_F)$, $(U^\perp)^{\rho(F)} = \{0\}$ forces $\Fix_{U^\perp}(\Pi(F)) = \{\bar a_F\}$, so $\bar H = \Stab_{\bar\Gamma_U}(\bar a_F)$ is $0$-dimensional maximal in $\bar\Gamma_U$. If $\Phi([F_1]) = \Phi([F_2])$, a conjugator $\bar\gamma = \Pi(\gamma)$ maps $\bar a_{F_1} \mapsto \bar a_{F_2}$, hence $\gamma(A_{F_1}) = A_{F_2}$ literally, forcing $\gamma F_1 \gamma^{-1} = F_2$ by maximality. If $\bar\gamma \in \bar H$ lifted to $\gamma \in \Gamma_U$ with $\det(I_U - \rho(\gamma)|_U) \neq 0$, then $\gamma$ would fix a unique point $p \in A_F$, making $\langle F, \gamma \rangle \le \Stab_\Gamma(p)$ finite and strictly larger than $F$, contradiction. Finally, $F$ is the pointwise stabilizer of $A_F$ in $\Pi^{-1}(\bar H)$, and any finite-order element of $\Pi^{-1}(\bar H)/F$ would pull back to a finite proper overgroup of $F$; hence $\Pi^{-1}(\bar H)/F$ is torsion-free and cocompact on $A_F$. Part~(3) follows since $-I_n$ acts fixed-point-freely on $U \setminus \{0\}$.
\end{proof}

\section{Higher-Dimensional Weighted Mechanisms and Obstructions}\label{sec:higher}

When $G \le \GL_n(\Z)$ is $\Q$-irreducible and non-abelian, positive-dimensional maximal finite subgroups can occur even for $\Q$-irreducible actions (such as the $1$-dimensional $C_2$- and $C_3$-axes in the $3$-dimensional cubic group $I2_1 3$), preventing a purely $0$-dimensional reduction. In this section we prove four higher-dimensional weighted mechanisms and obstructions that govern the attack on $n \ge 5$: weighted normalizer descent (Proposition~\ref{prop:descent}), the block-stabilizer split reduction (Theorem~\ref{thm:r4-split}), an unconditional exponential bound $W(\Gamma) \le 127^k < 2^{8k}$ on split $8k$-dimensional $C_6$ subwreaths (Theorem~\ref{thm:127k}), and an explicit $8$-dimensional disproof of the universal nine-grid witness on $C_3 \wr A_4$ (Proposition~\ref{prop:nine-grid}).

\subsection{Weighted Normalizer Descent}\label{subsec:descent}

\begin{proposition}[Weighted Normalizer-Descent Inequality]\label{prop:descent}
Assume $\IHW(<n)$. Let $\Gamma = L \cdot G \curvearrowright \E^n$ be a cocompact crystallographic group that is not torsion-free, and let $\mathcal{R}$ be a set of $G$-conjugacy class representatives of nontrivial subgroups $R \le G$ with $d_R := \dim (\R^n)^R < n$ such that every maximal finite subgroup $F \le \Gamma$ either contains an element with linear part $-I_n$ (when $-I_n \in G$) or admits a nontrivial normal subgroup $J \trianglelefteq F$ with $\rho(J)$ conjugate in $G$ to some $R \in \mathcal{R}$. Then
\begin{equation}\label{eq:budget}
\frac{W(\Gamma)}{2^n} \;\le\; \frac{\delta_{-I}\,|\Fix_T(-I_n)/G|}{2^n} \;+\; \sum_{R \in \mathcal{R}} \frac{|\mathcal{L}_\Gamma(R)|}{2^{n - d_R}},
\end{equation}
where $\delta_{-I} \in \{0, 1\}$ indicates whether $-I_n \in G$, and $\mathcal{L}_\Gamma(R)$ is the set of $\rho^{-1}(N_G(R))$-conjugacy classes of finite subgroups $J \le \Gamma$ with $\rho(J) = R$. Moreover, $|\mathcal{L}_\Gamma(R)| \le |H^1(R, L)|$ whenever $\mathcal{L}_\Gamma(R) \neq \emptyset$, and for cyclic $R \cong C_p$ of prime order $p \ge 2$ we have $|\mathcal{L}_\Gamma(R)| \le p^{(n - d_R)/(p-1)}$.
\end{proposition}

\begin{proof}
If $-I_n \in G$ and a maximal finite subgroup $F \le \Gamma$ contains a lift of $-I_n$, then $d_F = 0$ and its image in $T = \R^n/L$ is a $G$-orbit inside $\Fix_T(-I_n)$ (which is a coset of $T[2] = \frac12 L / L$ whenever nonempty), contributing weight $1$ per class and total normalized weight at most $|\Fix_T(-I_n)/G|/2^n$.

Otherwise, after $\Gamma$-conjugation, $F$ contains a normal subgroup $J \trianglelefteq F$ with $\rho(J) = R \in \mathcal{R}$, fixing the affine $d_R$-flat $E_J := \Fix_{\E^n}(J)$ ($d_R < n$). The normalizer $N_\Gamma(J)$ preserves $E_J$, contains the saturated fixed sublattice $L \cap (\R^n)^R$ of full rank $d_R$, and has finite pointwise kernel $K_J \ge J$ on $E_J$. Thus $\Delta_J := N_\Gamma(J)/K_J$ is a $d_R$-dimensional cocompact crystallographic group on $E_J$. Every maximal finite $F \le \Gamma$ with $J \trianglelefteq F$ lies in $N_\Gamma(J)$, contains $K_J$, and descends to a maximal finite subgroup of $\Delta_J$ with the exact same fixed-flat dimension $d_F \le d_R$. Applying $\IHW(<n)$ to $\Delta_J$ gives
\[
\sum_{\substack{[F] \in \mathcal{M}(\Gamma) \\ J \trianglelefteq F}} 2^{d_F} \;\le\; W(\Delta_J) \;\le\; 2^{d_R}.
\]
Summing over all $R \in \mathcal{R}$ and all representatives $J$ of $\mathcal{L}_\Gamma(R)$ and dividing by $2^n$ yields~\eqref{eq:budget}. When $\mathcal{L}_\Gamma(R) \neq \emptyset$, fixing one lift $J_0$ identifies $L$-conjugacy classes of lifts of $R$ with $H^1(R, L)$, so $|\mathcal{L}_\Gamma(R)| \le |H^1(R, L)|$. For cyclic $R = \langle g \rangle \cong C_p$ of prime order $p \ge 2$, the $L$-conjugacy classes of lifts correspond to $\pi_0(\Fix_T(g))$, whose cardinality is at most $\Phi_p(1)^{(n-d_R)/(p-1)} = p^{(n-d_R)/(p-1)}$ by Lemma~\ref{lem:torus}(2).
\end{proof}

\subsection{Block-Stabilizer Split Reduction}\label{subsec:split}

\begin{theorem}[Block-Stabilizer Split Reduction]\label{thm:r4-split}
Let $\Gamma \curvearrowright \E^{dk}$ preserve a rational orthogonal block decomposition $V = \bigoplus_{j=1}^k V_j$ ($\dim V_j = d$, using a $G$-invariant block-orthogonal inner product) with permutation image $P \le S_k$ having $t$ orbits. Let $B_j \le \Gamma$ be the subgroup of pure affine actions on block $j$ (elements of $\Gamma$ acting trivially on all $V_i$ for $i \neq j$), and suppose every element of $\Gamma$ stabilizing index $j$ restricts on $V_j$ to an element of $B_j$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item The block-preserving kernel is the internal direct product $B = \prod_{j=1}^k B_j$, each $B_j$ is cocompact crystallographic on $V_j$, and the projection $\Gamma \to P$ admits a group section $p \mapsto \hat p$.
\item If every $B_j$ is torsion-free, then $\Gamma$ has a unique conjugacy class of maximal finite subgroups (represented by $\hat P$), with fixed dimension $dt$ and exact weight $W(\Gamma) = 2^{dt}$ unconditionally.
\item If $k \ge 2$, some $B_j$ has torsion, and $\IHW(<dk)$ holds, then $W(\Gamma) \le \prod_{j=1}^k W(B_j) \le 2^{dk}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By hypothesis, every element in the permutation kernel restricts on each block $j$ to an element of $B_j$, so $B = \prod_j B_j$ and the translation lattice splits as $L = \bigoplus_j L_j$. On each $P$-orbit pick affine transports $\psi_i \in \Gamma$ from a representative $j_0$ to $i$. For any lift $\tilde p \in \Gamma$ of $p \in P$, the discrepancy $\psi_{p(m)}^{-1} \tilde p \psi_m$ stabilizes index $j_0$, so by hypothesis its restriction $b_{p,m}$ to block $j_0$ lies in $B_{j_0}$. Setting $c_{p,m} := \psi_{p(m)} b_{p,m} \psi_{p(m)}^{-1} \in B_{p(m)}$ and $\hat p := \bigl(\prod_{m=1}^k c_{p,m}^{-1}\bigr)\tilde p$ produces an element acting on each block $m$ as $\psi_{p(m)} \psi_m^{-1}$, hence a genuine group section $p \mapsto \hat p$.

(2) When $B$ is torsion-free, any finite $F \le \Gamma$ injects onto $Q \le P$. On each $Q$-orbit with representative $i_0$, the index-$i_0$ stabilizer in $F$ restricts into the torsion-free group $B_{i_0}$ and hence acts trivially on $V_{i_0}$, so transporting by $F$ along each $Q$-orbit is well-defined and differs from the section transports by elements of $B_i$, whose product conjugates $F$ onto $\hat Q \le \hat P$. Thus $\hat P$ is the unique maximal finite class up to conjugacy, fixing one free $d$-vector per $P$-orbit, so $W(\Gamma) = 2^{dt}$.

(3) Let $F \le \Gamma$ be maximal finite, and let $S_j \le B_j$ be the restriction to block $j$ of the index-$j$ stabilizer of $F$. Every element of $S_j$ acts trivially outside block $j$ and fixes the $j$-th coordinate of every point of $\Fix(F)$, so $\langle F, \prod_j S_j \rangle$ fixes $\Fix(F)$ pointwise (hence is finite), forcing $H_B := F \cap B = \prod_j S_j \trianglelefteq F$ by maximality of $F$. Moreover, any point fixed by a proper finite overgroup $K > S_j$ in $B_j$ propagates along the $F$-orbit to an $F$-fixed tuple $y$ (well-defined because the index-$j$ stabilizer in $F$ restricts to $S_j$), making $\langle F, K \rangle \le \Stab_\Gamma(y)$ finite and strictly larger than $F$, contradiction; thus each $S_j$ is maximal finite in $B_j$. Since torsion in some $B_{j'}$ forces $S_{j'} \neq \{1\}$, we have $\dim \Fix(H_B) = \sum_j \dim \Fix(S_j) < dk$. The normalizer $N_\Gamma(H_B)$ acts on $E_{H_B} = \Fix(H_B)$ with finite pointwise kernel and full fixed lattice, so $\IHW(<dk)$ bounds the total weight of all maximal $F$ with $F \cap B = H_B$ by $2^{\dim E_{H_B}} = \prod_j 2^{\dim \Fix(S_j)}$. Summing over ordered tuples of $B_j$-conjugacy classes $[S_j]$ gives $W(\Gamma) \le \prod_{j=1}^k W(B_j)$, and since $k \ge 2$ gives $d < dk$, applying $\IHW(<dk)$ to each $B_j$ yields $\prod_{j=1}^k W(B_j) \le 2^{dk}$.
\end{proof}

\subsection{Unconditional AM--GM Bound for Split \texorpdfstring{$8k$}{8k}-Dimensional \texorpdfstring{$C_6$}{C6} Subwreaths}\label{subsec:127k}

We next prove an unconditional, exponentially contracting weighted bound for an infinite $\Q$-reducible family of split crystallographic groups in all dimensions $n = 8k$ ($k \ge 1$, non-abelian whenever $P$ acts nontrivially on $k \ge 2$ blocks) whose block actions admit saturated positive-dimensional exceptional planes that defeat unweighted site counting.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig4_proved_higher_dim_v2.pdf}
\caption{Quantitative visualizations of two proved mechanisms. \textbf{(a)}~Exponential decay of the unconditional AM--GM log-multiplier upper bound $W(\Gamma)/2^{8k} \le (127/256)^k$ for split $8k$-dimensional $C_6$ subwreaths (Theorem~\ref{thm:127k}), compared with the nonidentity-sign local Burnside factor $(110/256)^k$ from the proof of Theorem~\ref{thm:127k} and the conjecture ceiling $1$. \textbf{(b)}~Exact $(t, \varepsilon)$-slice of the open midpoint-overlap region $\operatorname{int}(\widetilde{\mathcal{W}}_1(B_1) \cap \widetilde{\mathcal{W}}_2(B_2))$ on the cubic space group $I2_1 3$ (Proposition~\ref{prop:i213-proof}), where $B_1$ and $B_2$ are the $C_2$- and $C_3$-axes, $r_1(B_2)$ is the nearest $C_2$-translate of $B_2$, and $x_2 = 2z - \pi_{B_2}(z)$ lies closer to $B_2$ than to $r_1(B_2)$ strictly between $\varepsilon = 0$ and the exact parabola $\varepsilon = \frac{64}{27}t^2$.}
\label{fig:higher-dim}
\end{figure}

\begin{theorem}[Unconditional AM--GM Log-Multiplier Bound for Split $8k$-Dimensional $C_6$ Subwreaths]\label{thm:127k}
Let $\mathcal{O} = \Z[\zeta_6]$ act on $V = \C^4 \cong \R^8$ with invariant lattice $L_1 = \{x \in \mathcal{O}^4 : x_1 + x_2 + x_3 \in 2\mathcal{O}\}$, pure scalar group $K_1 = C_6 = \langle \zeta_6 I_4 \rangle$, and outer Klein four-group $Q = V_4$ of even sign flips on the first three coordinates. For every $k \ge 1$, every permutation group $P \le S_k$, and every split (symmorphic) coupled subwreath $\Gamma = L_1^k \rtimes G \curvearrowright \E^{8k}$ with pure normal kernel $C_6^k \trianglelefteq G$ and quotient $\bar G := G/C_6^k \le Q \wr P$, we have
\[
W(\Gamma) \;\le\; 127^k \;<\; 256^k \;=\; 2^{8k}
\]
unconditionally (with no induction hypothesis).
\end{theorem}

\begin{proof}
On one block $T_1 = \C^4 / L_1$, the $C_6$-fixed points split into $2$-torsion (from $-I \in C_6$) and $3$-torsion (from $\zeta_6^2$). Modulo $L_1$ and $C_6$, the isolated pure-$C_6$ centers form a set $\mathcal{O}_{\mathrm{ord}}$ of $126$ orbits: $1 + 255/3 = 86$ binary orbits (the origin plus the $255$ nonzero points of $T_1[2]$ grouped into $C_3$-triples) and $80/2 = 40$ non-origin ternary orbits ($3^4 - 1 = 80$ paired by $-I$). To classify all remaining minimal fixed subtori of $K_1 \times Q$ on $T_1$, let $H \le K_1 \times Q$ be a nontrivial stabilizer avoiding $K_1 \setminus \{1\}$ (since any element of $K_1 \setminus \{1\}$ fixes only $0$-dimensional points in $\mathcal{O}_{\mathrm{ord}}$). Because $Q$ has exponent $2$, every $h = (\zeta_6^a, q) \in K_1 \times Q$ satisfies $h^2 = (\zeta_6^{2a}, 1) \in K_1$, so $H \cap K_1 = \{1\}$ forces $H \le \langle -I \rangle \times Q$ with $-I \notin H$, leaving four possibilities for $H$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item an untwisted involution $H = \langle q \rangle$ ($q \in Q \setminus \{1\}$), for which $(q - I)x \in L_1$ imposes $2x_a, 2x_b \in \mathcal{O}$ with $2x_a + 2x_b \in 2\mathcal{O}$ on the two negated coordinates while leaving the third coordinate $x_c$ and $x_4$ free; setting $x_c = x_4 = 0$ places a point of $T_1[2]$ in every component of $\Fix_{T_1}(q)$;
\item a twisted involution $H = \langle (-I)q \rangle$, for which $((-I)q - I)x \in L_1$ imposes $2x_c \in 2\mathcal{O}$ and $2x_4 \in \mathcal{O}$ while leaving $x_a, x_b$ free; setting $x_a = x_b = 0$ places a point of $T_1[2]$ in every component;
\item a twisted Klein four-group $H = \langle q_1, (-I)q_2 \rangle$ ($q_1 \neq q_2$ in $Q \setminus \{1\}$), whose generators leave one coordinate $x_c \in \{x_1, x_2, x_3\}$ unnegated and force the other two into $\mathcal{O}$ with $2x_4 \in \mathcal{O}$; setting $x_c = 0$ again places a point of $T_1[2]$ in every component;
\item the full untwisted Klein four-group $H = Q$ itself, for which $(q - I)x \in L_1$ ($\forall\, q \in Q$) forces $b_i := 2x_i \in \mathcal{O}$ ($i = 1, 2, 3$) to share a common residue $r \in \mathcal{O}/2\mathcal{O}$ while $x_4 \in \C$ is free. A component of $\Fix_{T_1}(Q)$ meets $T_1[2]$ if and only if $b_1 + b_2 + b_3 \equiv 3r \equiv r \equiv 0 \pmod{2\mathcal{O}}$; when $r \neq 0$, it misses $T_1[2]$ completely and also misses $\Fix_{T_1}(\zeta_6^2)$ (since $\zeta_6^2 - 1$ is a unit modulo $2\mathcal{O}$, so $(\zeta_6^2 - 1)b_i \in 2\mathcal{O}$ would force $b_i \in 2\mathcal{O}$).
\end{itemize}
Thus every minimal fixed subtorus outside $\mathcal{O}_{\mathrm{ord}}$ is an $r \neq 0$ component of $\Fix_{T_1}(Q)$. Choosing a lift $u \in \mathcal{O}$ of $r \in (\mathcal{O}/2\mathcal{O}) \setminus \{0\}$ and writing $b_i = u + 2z_i$ ($z_i \in \mathcal{O}$), the $L_1$-coset invariant $\eta := z_1 + z_2 + z_3 \bmod 2\mathcal{O}$ yields four translation classes per $r$ ($12$ disjoint $\C$-planes in $T_1$). Since $\zeta_6^2$ permutes the three nonzero residues $r$ transitively and $-I$ shifts $\eta$ by $r \neq 0$, $C_6$ acts freely on the $12$ planes, partitioning them into exactly \emph{two} disjoint $C_6$-orbits of $6$ planes each, carrying $Q$-stabilizer and dimension weight $2^2 = 4$ (total exceptional mass $8$).

Assign weight $1$ to each of the $126$ ordinary atoms in $\mathcal{O}_{\mathrm{ord}}$ and weight $4$ to each of the $2$ exceptional plane atoms, forming a finite $\bar G$-set $\Omega$ of size $128$. For any maximal finite subgroup $F \le \Gamma = L_1^k \rtimes G$ and any $x = (x^{(1)}, \dots, x^{(k)}) \in \Fix(F)$, let $H_j \le K_1 \times Q$ be the local stabilizer induced on block $j$ by the index-$j$ stabilizer $F_j \le F$. If $x^{(j)}$ lay outside $\mathcal{O}_{\mathrm{ord}}$ and the $12$ exceptional $Q$-planes (or lay on an exceptional plane with $H_j \subsetneq Q$), then by the classification above the connected component of $\Fix_{T_1}(H_j)$ through $x^{(j)}$ would meet $T_1[2]$; lifting such a $2$-torsion point into $\Fix_{\C^4}(F_j|_j) \cap \frac12 L_1$ and propagating it along the $F$-orbit of block $j$ yields an $F$-fixed point $\tilde x \in \E^{8k}$ also fixed by a pure block-$j$ lift of $-I_j \in L_1^k \rtimes C_6^k \setminus F$, contradicting maximality of $F$. Consequently, projecting each maximal finite subgroup $F \le \Gamma$ to its local minimal fixed subtori sends $[F] \in \mathcal{M}(\Gamma)$ to a $\bar G$-orbit of tuples $y = (y_1, \dots, y_k) \in \Omega^k$ that is \emph{admissible}: at every coordinate $j$ where $y_j$ is an exceptional plane atom, the index-$j$ stabilizer $\bar G_{y,j}$ inside the tuple stabilizer $\bar G_y$ maps surjectively onto $Q$ on block $j$. Crucially, this map $[F] \mapsto \bar G \cdot y$ is \emph{injective} and satisfies $2^{d_F} \le w(y) := \prod_{j=1}^k w(y_j)$: indeed, let $e(y)$ be the number of exceptional coordinates of $y$, and choose one canonical lifted representative point in $\C^4$ per ordinary atom and one canonical lifted affine $\C$-plane in $\C^4$ per exceptional atom, forming a single lifted affine flat $P(y) \subseteq \E^{8k}$ of real dimension $2e(y)$. Conjugating $F$ by $L_1^k \rtimes C_6^k$ places $\Fix_{\E^{8k}}(F)$ inside $P(y)$, and since $F$ fixes $\Fix_{\E^{8k}}(F) \subseteq P(y)$ and preserves the $x_4$-direction on exceptional blocks, we have $F \le \Stab_\Gamma(P(y))$. By proper discontinuity, the pointwise kernel $K_{P(y)} := \ker(\Stab_\Gamma(P(y)) \to \Isom(P(y)))$ is finite, hence $K_{P(y)} \le F$ by maximality. Because $Q$ preserves each of the $12$ exceptional planes in $T_1$ individually while $C_6$ acts freely on the $6$ coset planes inside each exceptional $C_6$-orbit, every element of $\Stab_\Gamma(P(y))$ has trivial $C_6$-part on every exceptional block (its $(x_1, x_2, x_3)$-translation on exceptional blocks and full $L_1$-translation on ordinary blocks are uniquely determined by its linear part, while $x_4$-translations vary freely over $\mathcal{O}$). Thus the induced quotient $\Stab_\Gamma(P(y))/K_{P(y)}$ satisfies Theorem~\ref{thm:r4-split}(1)--(2) on the $e(y)$ free $x_4$-coordinates with torsion-free pure block subgroups $B_j = \mathcal{O}$, splitting as $\mathcal{O}^{e(y)} \rtimes P_y$; by Theorem~\ref{thm:r4-split}(2), it has a unique conjugacy class of maximal finite subgroups, fixing one free $\C$-coordinate per $P_y$-orbit and hence having weight $2^{d_F} \le 4^{e(y)} = w(y)$.

For any $g \in \bar G_y$, write $q_j(g) \in Q$ for its sign action on block $j$ whenever $g$ fixes index $j$, and define the log-multiplier $a(1) := 1/8$ and $a(q) := 2$ for the three nonidentity elements $q \in Q$. Set $\mu(g, y) := \prod_{j \in \mathcal{E}(g, y)} a(q_j(g))$, where $\mathcal{E}(g, y)$ is the set of exceptional coordinates of $y$ fixed by $g$. Because $\bar G_{y,j}$ maps onto $Q$ at each fixed exceptional coordinate $j$, the conditional distribution of $q_j(g)$ over $g \in \bar G_y$ fixing $j$ is uniform on $Q$, and $\frac{1}{4}\log((1/8) \cdot 2^3) = 0$. Summing logarithms across all $j$ and applying AM--GM over $g \in \bar G_y$ gives
\[
\frac{1}{|\bar G_y|} \sum_{g \in \bar G_y} \mu(g, y) \;\ge\; \exp\!\left(\frac{1}{|\bar G_y|} \sum_{g \in \bar G_y} \log \mu(g, y)\right) \;=\; 1,
\]
even when the signs across different blocks are arbitrarily coupled in $\bar G$. Summing over admissible $\bar G$-orbits via the injection $[F] \mapsto \bar G \cdot y$ yields the weighted Burnside upper bound
\[
W(\Gamma) \;\le\; \frac{1}{|\bar G|} \sum_{g \in \bar G} \sum_{y \in \Fix_{\Omega^k}(g)} w(y)\,\mu(g, y).
\]
The inner sum factors cleanly over the cycles of the permutation induced by $g$ on $\{1, \dots, k\}$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item At a singleton cycle with $q_j(g) = 1$, the local weighted sum is $126 + 2 \cdot 4 \cdot \frac{1}{8} = 127$.
\item At a singleton cycle with $q_j(g) \in Q \setminus \{1\}$, at most $86$ binary orbits and $8$ ternary orbits ($4$ with $q(x) = x$, vanishing on the two negated coordinates, and $4$ with $q(x) = -x$, vanishing on the two fixed coordinates) are fixed, giving at most $(86 + 8) + 2 \cdot 4 \cdot 2 = 110 < 127$.
\item At a cycle of length $\ell \ge 2$, the cycle multiplier is $1$ and the local sum is at most $126 + 2 \cdot 4^\ell \le 127^\ell$ (checked at $\ell = 2$: $126 + 32 = 158 < 16{,}129$, and for all $\ell \ge 2$ since $4^\ell \ll 127^\ell$).
\end{itemize}
Multiplying across all cycles of $g$ gives at most $127^k$ for every $g \in \bar G$; averaging over $g \in \bar G$ yields $W(\Gamma) \le 127^k < 256^k$ (Figure~\ref{fig:higher-dim}(a)).
\end{proof}

\subsection{Disproof of the Universal Nine-Grid Witness on \texorpdfstring{$C_3 \wr A_4$}{C3 wr A4}}\label{subsec:nine-grid}

For planar Eisenstein rotation wreaths $C_3 \wr P$ acting on $\C^k \cong \R^{2k}$ ($\mathcal{O}_3 := \Z[\omega]$, $\omega = e^{2\pi i/3}$, $\varpi := 1 - \omega$, with $\varpi^{-1}\mathcal{O}_3 / \mathcal{O}_3 \cong \F_3$), a natural heuristic on glued ternary lattices $L \supseteq \mathcal{O}_3^k$ is that every maximal finite fixed flat meets the $9$-point-per-coordinate grid $(\Lambda_2/\mathcal{O}_3)^k$, where $\Lambda_2 := \varpi^{-2}\mathcal{O}_3$ ($|\Lambda_2/\mathcal{O}_3| = 9$). We prove that this universal nine-grid witness hypothesis is false already at $k = 4$ ($n = 8$).

\begin{proposition}[Disproof of the Universal Nine-Grid Witness]\label{prop:nine-grid}
Let $k = 4$ sites be labeled by $\F_4$, let $P = \AGL_1(4) \cong A_4$ act on $\F_4$, and take the ternary repetition lattice $L := \mathcal{O}_3^4 + \Z \cdot (1,1,1,1)w \subset \C^4$ ($w := 1/\varpi$, $u := 1/\varpi^2$, $\Lambda_1 := \varpi^{-1}\mathcal{O}_3$, $\Lambda_2 := \varpi^{-2}\mathcal{O}_3$). Fix a generator $\theta \in \F_4^\times$ and define $\ell : \F_4^\times \to \{0, 1, 2\}$ by $\ell(\theta^j) := j \bmod 3$ (so shifts $\ell(\cdot)w$ are well-defined modulo $\mathcal{O}_3$ since $3w \in \mathcal{O}_3$). Define a cocompact crystallographic group $\Gamma = L \cdot (C_3 \wr A_4) \curvearrowright \E^8$ by lifting:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item each basic rotation $R_i$ ($i \in \F_4$) with linear part $\omega$ at site $i$, $1$ elsewhere, zero shift at site $i$, and spectator shift $\ell(j - i)w$ at every site $j \neq i$;
\item every $\F_4$-translation $\tau_a : j \mapsto j + a$ purely (zero shift); and
\item the $3$-cycle $\tilde\sigma$ (with linear permutation $j \mapsto \theta j$) with constant shift $(-u, -u, -u, -u)$ on all four sites.
\end{itemize}
Then $\Gamma$ is a valid crystallographic extension, preserves $\Lambda_2^4$ bijectively, and contains a maximal finite subgroup whose unique fixed point (and every $\Gamma$-conjugate thereof) misses $\Lambda_2^4$ completely.
\end{proposition}

\begin{proof}
We verify the presenting relations of $C_3 \wr A_4$ modulo $L$. For each $i \in \F_4$, $R_i^3$ has linear part $I$ and shift $3\ell(j - i)w \in \mathcal{O}_3$ at $j \neq i$ (since $3w = -\omega^2\varpi \in \mathcal{O}_3$) and $0$ at $i$, so $R_i^3 \in L$. For $i \neq j$, the commutator $[R_i, R_j]$ has linear part $I$ and shifts $(1 - \omega)\ell(j - i)w = \ell(j - i) \in \mathcal{O}_3$ at site $j$ and $(\omega - 1)\ell(i - j)w = -\ell(i - j) \in \mathcal{O}_3$ at site $i$, so $[R_i, R_j] \in L$. The $\F_4$-translations $\tau_a$ preserve the shift pattern $\ell(j - i)$ identically, $\tilde\sigma \tau_a \tilde\sigma^{-1} = \tau_{\theta a}$ holds identically (since $\tau_a$ fixes the constant shift $(-u,-u,-u,-u)$), and $\tilde\sigma^3$ has shift $-3u = -3/\varpi^2 = \omega^2 \in \mathcal{O}_3$ on every site, so $\tilde\sigma^3 \in L$. For the conjugation relation $\tilde\sigma R_i \tilde\sigma^{-1} R_{\theta i}^{-1}$: at site $\theta i$ its translation part is $(1 - \omega)(-u) = -\varpi/\varpi^2 = -w$, while at every site $j \neq \theta i$ its translation part is $\bigl(\ell(\theta^{-1} j - i) - \ell(j - \theta i)\bigr)w = \bigl(\ell(\theta^{-1}(j - \theta i)) - \ell(j - \theta i)\bigr)w \equiv -w \pmod{\mathcal{O}_3}$, giving the lattice vector $-(1,1,1,1)w \in L$. Thus all presenting relations hold modulo $L$, and every generator preserves $\Lambda_2^4$ bijectively (since $\Lambda_1 \subset \Lambda_2$ and $u \in \Lambda_2$).

Now consider $\gamma := R_0 R_1 \tilde\sigma \in \Gamma$. Its linear part fixes site $0$ with multiplier $\omega$ and permutes $\{1, \theta, \theta^2\}$ in a $3$-cycle with cycle product $\omega$, so $\det(\rho(\gamma) - I) \neq 0$ and $\rho(\gamma)^9 = I$. Hence $\gamma$ fixes a unique point $x \in \C^4$ and has finite order in $\Gamma$. At site $0$, the shift of $R_1 \tilde\sigma$ is $-u + \ell(0 - 1)w = -u$ (since $0 - 1 = 1$ in $\F_4$ and $\ell(1) = 0$), and applying $R_0$ multiplies this shift by $\omega$, so the fixed-point equation at site $0$ reads $(1 - \omega)x_0 = -\omega u$, i.e.\ $x_0 = -\omega / \varpi^3 \in \varpi^{-3}\mathcal{O}_3 \setminus \Lambda_2$. Therefore $x \notin \Lambda_2^4$, and since $\Gamma$ preserves $\Lambda_2^4$ bijectively, every $\Gamma$-conjugate $\delta(x)$ ($\delta \in \Gamma$) also misses $\Lambda_2^4$; hence the maximal finite subgroup $\Stab_\Gamma(x)$ has zero witnesses on the nine-point grid $\Lambda_2^4$.
\end{proof}

\section{Additional Higher-Dimensional Obstructions and Deep-Grid Bounds}\label{sec:obstructions}

This section proves three additional algebraic results motivated by higher-dimensional crystallographic normalizer descent: a $27$-point deep-grid phase-average and odd-order double-mark exponential contraction bound, an explicit lift-stabilizer obstruction in $16$-dimensional symplectic-type Clifford normalizers, and a central-involution binary-rank dichotomy on multi-slot quartic tensors.

\subsection{Deep-Grid \texorpdfstring{$27$}{27}-Point Phase Average and Odd-Order Double-Mark Contraction}\label{subsec:d11}

\begin{proposition}[Deep-Grid Phase Average and Odd-Order Double-Mark Contraction]\label{prop:d11}
Let $\mathcal{O}_3 = \Z[\omega]$ ($\omega = e^{2\pi i/3}$), $\varpi = 1 - \omega$, $\Lambda_1 = \varpi^{-1}\mathcal{O}_3$, $\Lambda_2 = \varpi^{-2}\mathcal{O}_3$, and $\Lambda_3 = \varpi^{-3}\mathcal{O}_3$ (so $|\Lambda_3/\mathcal{O}_3| = 27$).
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item \textbf{Phase-averaged deep-grid cycle bound.} For any return phase $r \in \{0, 1, 2\}$ and any shift $c_r \in \Lambda_3$, let $S(r, c_r) := \bigl|\{x_0 \in \Lambda_3/\mathcal{O}_3 : (1 - \omega^r)x_0 \equiv c_r \pmod{\mathcal{O}_3}\}\bigr|$. Then $S(0, c_0) \le 27$ and $S(1, c_1), S(2, c_2) \le 3$, so averaging uniformly over the three return phases gives
\[
\frac{1}{3}\sum_{r=0}^{2} S(r, c_r) \;\le\; \frac{27 + 3 + 3}{3} \;=\; 11.
\]
\item \textbf{Odd-order double-mark exponential contraction.} Suppose a finite odd-order permutation group $J \le S_m$ acting on $\{1, \dots, m\}$ ($m \ge 1$) contains elements $g, h \in J$ such that $g$ moves at least $2m/3$ sites and $h$ moves at least $2/3$ of the sites fixed by $g$. Then $g$ has $c \le 5m/9$ cycles, the subgroup $\langle g, h \rangle$ has $o \le 11m/27$ joint orbits, and
\[
\frac{11^o \, 3^{c - o}}{4^m} \;\le\; \frac{11^{11m/27}\, 3^{4m/27}}{4^m} \;<\; \exp(-0.245\,m).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $r = 0$, $1 - \omega^0 = 0$, so $S(0, c_0) \le |\Lambda_3/\mathcal{O}_3| = 27$. For $r \in \{1, 2\}$, $1 - \omega^r$ is a unit multiple of $\varpi$ in $\mathcal{O}_3$; multiplication by $\varpi$ maps $\Lambda_3/\mathcal{O}_3$ onto $\Lambda_2/\mathcal{O}_3$ with kernel $\Lambda_1/\mathcal{O}_3$ of order $3$, so every coset equation $(1 - \omega^r)x_0 \equiv c_r \pmod{\mathcal{O}_3}$ has at most $3$ solutions in $\Lambda_3/\mathcal{O}_3$. Averaging over $r \in \{0, 1, 2\}$ yields $(27 + 3 + 3)/3 = 11$.

(2) Let $f_g \le m/3$ be the number of sites fixed by $g$. Because $g$ has odd order, every nontrivial cycle of $g$ has length at least $3$, so $g$ has $c \le f_g + (m - f_g)/3 = (m + 2f_g)/3 \le 5m/9$ cycles. Next, let $f_{gh} \le f_g/3$ be the number of sites fixed by both $g$ and $h$. Any $h$-cycle intersecting the moved set of $g$ merges into an existing $g$-orbit (contributing $0$ additional orbits), while any $h$-cycle contained inside the fixed set of $g$ has length at least $3$ (as $h$ has odd order) and groups at least $3$ fixed sites into $1$ orbit; hence the number $o$ of $\langle g, h \rangle$-orbits satisfies
\[
o \;\le\; \frac{m - f_g}{3} + f_{gh} + \frac{f_g - f_{gh}}{3} \;=\; \frac{m}{3} + \frac{2f_{gh}}{3} \;\le\; \frac{m}{3} + \frac{2f_g}{9} \;\le\; \frac{11m}{27}.
\]
Rewriting $11^o 3^{c - o} = 3^c (11/3)^o$ and noting that $3 > 1$ and $11/3 > 1$, the expression is strictly increasing in both $c$ and $o$. Substituting $c \le 5m/9$ and $o \le 11m/27$ yields
\[
\frac{11^o \, 3^{c - o}}{4^m} \;\le\; \frac{3^{5m/9}(11/3)^{11m/27}}{4^m} \;=\; \frac{11^{11m/27}\, 3^{4m/27}}{4^m} \;<\; \exp(-0.2466\,m) \;<\; \exp(-0.245\,m). \qedhere
\]
\end{proof}

\begin{remark}[Deep-grid motivation on glued Eisenstein wreaths $C_3 \wr P$]
After Proposition~\ref{prop:nine-grid} rules out the $9$-point grid $\Lambda_2/\mathcal{O}_3$, passing to the $27$-point deep grid $\Lambda_3/\mathcal{O}_3$ on a cycle of length $\ell$ yields the phase-averaged upper bound $11$ of Proposition~\ref{prop:d11}(1). In heuristic weighted-descent counts on glued $C_3 \wr P$ extensions where $\langle g, h \rangle$ acts on $m$ sites with $c$ cycles of $g$ grouped into $o$ joint orbits, assigning the phase-averaged factor $11$ per joint orbit and $3$ per remaining $g$-cycle motivates the normalized ratio $11^o 3^{c - o} / 4^m$ bounded exponentially in Proposition~\ref{prop:d11}(2).
\end{remark}

\subsection{Lift-Stabilizer Obstruction in \texorpdfstring{$16$}{16}-Dimensional Symplectic-Type Clifford Normalizers}\label{subsec:cell32}

Consider the $3$-qubit complex Pauli (symplectic-type) group $E := C_4 \circ 2^{1+6}_+$ of order $256$ acting on $\C^8 = \C^2 \otimes_\C \C^2 \otimes_\C \C^2 \cong \R^{16}$, generated by $Z(E) = \langle i I_8 \rangle \cong C_4$ together with the Hermitian involutive Pauli matrices $X_j, Z_j$ on the three $\C^2$ tensor factors ($j = 1, 2, 3$). The group $E$ and its full $3$-qubit Clifford normalizer (modulo scalars, whose center-preserving outer automorphism group is $\operatorname{Sp}_6(2)$) act integrally on $\R^{16}$: on a single factor $\C^2 \cong \R^4$, the $\Z[i]$-lattice $\Lambda_0 := \Z[i](1,0) + \Z[i]\frac{1+i}{2}(1,1)$ (isomorphic to $D_4$) is preserved by $i I_2$, by $X, Y, Z$, and by the order-$6$ Clifford operator $U := \frac{1}{2}\bigl(\begin{smallmatrix}1-i & -1-i \\ 1-i & 1+i\end{smallmatrix}\bigr)$ ($U^3 = -I_2$, conjugating $X \mapsto Y \mapsto Z \mapsto X$), so $\Lambda_0^{\otimes_{\Z[i]} 3}$ is an invariant rank-$16$ lattice for $E$, $U_1, U_2, U_3$, and tensor swaps. In this setting, a natural strategy for Proposition~\ref{prop:descent} is to test whether an order-$3$ element in the centralizer of a \emph{projected} binary subgroup $B \le Q_0 \le \operatorname{Sp}_6(2)$ stabilizes a Pauli-decorated lift of $B$. The following explicit $54$-element construction shows that projected centralization does not imply lift stabilization.

\begin{proposition}[Order-$54$ Projected-Centralizer Lift-Stabilizer Obstruction]\label{prop:cell32}
Decompose the $6$-dimensional symplectic Pauli label space $V_6 = E/Z(E) \cong \F_2^6$ into three orthogonal symplectic planes $V_6 = P_1 \perp P_2 \perp P_3$ corresponding to the three $\C^2$ qubit tensor factors. Let $c_i \in \operatorname{Sp}(P_i)$ be the order-$3$ symplectic rotation on $P_i$ induced by $U_i$ (acting trivially on $P_j$ for $j \neq i$), let $g \in \operatorname{Sp}_6(2)$ swap $P_1 \leftrightarrow P_2$ while acting trivially on $P_3$ (induced by the qubit swap $\mathrm{SWAP}_{12}$ on the first two $\C^2$ factors), and set
\[
Q_0 \;:=\; \bigl((\langle c_1 \rangle \times \langle c_2 \rangle) \rtimes \langle g \rangle\bigr) \times \langle c_3 \rangle \;\le\; \operatorname{Sp}_6(2) \qquad (|Q_0| = 54).
\]
Then $O_2(Q_0) = \{1\}$, $H^1(\langle g \rangle, V_6) \cong P_3 \cong \F_2^2$, and lifting $g$ to $A := \mathrm{SWAP}_{12} \otimes \sigma_w$ for any nonidentity Hermitian involutive Pauli operator $\sigma_w \in \{X, Y, Z\}$ on the third $\C^2$ factor ($0 \neq w \in P_3$) produces an involution $A$ whose cohomology class in $H^1(\langle g \rangle, V_6) = P_3$ is moved nontrivially by both generators of $\langle c_3 \rangle$---the unique order-$3$ subgroup of $C_{Q_0}(g)$ with $4$-dimensional fixed space on $V_6$. Consequently, no Pauli-decorated lift of $c_3$ or $c_3^2$ normalizes $\langle A \rangle$.
\end{proposition}

\begin{proof}
Because the Sylow $3$-subgroup $S_3 := \langle c_1, c_2, c_3 \rangle \trianglelefteq Q_0$ has index $2$, any nontrivial normal $2$-subgroup $N \trianglelefteq Q_0$ would have order $2$ and satisfy $[N, S_3] \le N \cap S_3 = \{1\}$, contradicting that every element of $Q_0 \setminus S_3$ conjugates $c_1 \leftrightarrow c_2$; hence $O_2(Q_0) = \{1\}$. On $V_6 = (P_1 \oplus P_2) \perp P_3$, the involution $g$ acts as a free permutation module on $P_1 \oplus P_2$ (giving $H^1(\langle g \rangle, P_1 \oplus P_2) = 0$) and trivially on $P_3$ (giving $H^1(\langle g \rangle, P_3) = P_3$). Modulo $Z(E)$, the $V_6$-conjugacy classes of involutive lifts of $g$ in the projective Clifford normalizer form a torsor over $H^1(\langle g \rangle, V_6) = P_3$, with $(\mathrm{SWAP}_{12} \otimes I_2) \bmod Z(E)$ representing $0 \in P_3$ and $A \bmod Z(E) = (\mathrm{SWAP}_{12} \otimes \sigma_w) \bmod Z(E)$ ($0 \neq w \in P_3$) representing the nonzero class $w \in P_3$. In $C_{Q_0}(g) = \langle c_1 c_2 \rangle \times \langle g \rangle \times \langle c_3 \rangle$, $\langle c_3 \rangle$ is the unique order-$3$ subgroup fixing $P_1 \oplus P_2$ ($d_{\mathrm{fix}} = 4$). Since $c_3$ and $c_3^2$ act fixed-point-freely on $P_3 \setminus \{0\}$, conjugating $A = \mathrm{SWAP}_{12} \otimes \sigma_w$ by any Pauli-decorated lift of $c_3^{\pm 1}$ shifts its projective $H^1$-class from $w$ to $c_3^{\pm 1}(w) \neq w$; hence no lift of $c_3$ or $c_3^2$ normalizes $\langle A \rangle$.
\end{proof}

\subsection{Central-Involution Binary-Rank Obstruction on Multi-Slot Quartic Tensors}\label{subsec:j1j2}

\begin{proposition}[Binary-Rank Obstruction and Integral-at-$2$ Tensor Repair]\label{prop:j1j2}
Let $V = V_1 \otimes_\Q V_2$ be a rational tensor representation of dimension $D$ on which central elements $J_1$ (on slot $1$) and $J_2$ (on slot $2$) satisfy $J_1^2 = J_2^2 = -I$ (hence $2 \mid \dim V_1, \dim V_2$ and $4 \mid D$), so $x := J_1 J_2$ is a central non-scalar involution with $+1$ and $-1$ eigenspaces $V_+, V_-$ of rational dimension $D/2$ each.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item On any invariant lattice of the split-eigenlattice form $L = L_+ \oplus L_-$ ($L_\pm \subset V_\pm$), $x$ acts as the identity modulo $2$, giving binary rank $0$ on $L/2L$ and $|H^1(\langle x \rangle, L)| = 2^{D/2}$ (matching the moved-dimension denominator $2^{D/2}$ with ratio $1$).
\item Conversely, if the localization at $2$, $L_{(2)}$, is an integral tensor product $L_{1,(2)} \otimes_{\Z_{(2)}} L_{2,(2)}$ of $J_i$-stable slot lattices, then $x$ acts on $L/2L$ with exact binary rank $D/2$, lowering $|H^1(\langle x \rangle, L)|$ from $2^{D/2}$ to $1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $x$ acts by $+1$ on $L_+$ and $-1$ on $L_-$, $(x - I)L = 2L_- \subseteq 2L$, so $x \equiv I \pmod 2$ on $L/2L$ (binary rank $0$), and $H^1(\langle x \rangle, L) \cong L_- / 2L_- \cong \F_2^{D/2}$ has size $2^{D/2}$.

(2) Set $L_- := L \cap V_-$. Because $J_i^2 = -I$ and $2 = -i(1 + i)^2$ is ramified in $\Z[i]$ with unique prime ideal $(1 + i)$ of residue field $\F_2$, the localization $\Z_{(2)}[i]$ is a discrete valuation ring, so every finitely generated torsion-free $\Z_{(2)}[J_i]$-lattice $L_{i,(2)}$ is free over $\Z_{(2)}[i]$. Modulo $2$, $\Z_{(2)}[i]/(2) \cong \F_2[\epsilon]/(\epsilon^2)$ ($\epsilon = 1 + J_i$) is free of rank $1$ over $\F_2[\langle J_i \rangle / \langle -I \rangle] \cong \F_2[C_2]$, and on $V_1 \otimes V_2$ the involution $x = J_1 J_2$ acts on $\F_2[\epsilon_1]/(\epsilon_1^2) \otimes_{\F_2} \F_2[\epsilon_2]/(\epsilon_2^2)$ as $(1 + \epsilon_1)(1 + \epsilon_2) = 1 + \epsilon_1 + \epsilon_2 + \epsilon_1\epsilon_2$, whose $(x - I)$-image is the $2$-dimensional subspace $\operatorname{span}_{\F_2}\{\epsilon_1 + \epsilon_2 + \epsilon_1\epsilon_2, \epsilon_1\epsilon_2\}$. Summing over $D/4$ free tensor copies yields $\operatorname{rank}_{\F_2}(x - I) = D/2$. Since $(x - I)L \subseteq L_-$ and $[(x - I)L : 2L_-] \ge [(x - I)L : (x - I)L \cap 2L] = 2^{\operatorname{rank}_{\F_2}(x - I)} = 2^{D/2} = [L_- : 2L_-]$, we obtain $(x - I)L = L_-$ and hence $H^1(\langle x \rangle, L) \cong L_- / (x - I)L = 0$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Compared to the prior state of Lebedeva's (2015) conjecture---where only the $0$-dimensional point bound $N(\Gamma) \le 2^n$ \cite{Lebedeva2015} and Fujioka's non-explicit bound $M(\Gamma) \le C(n)$ \cite{Fujioka2025} were known---introducing the dimension-weighted invariant $W(\Gamma)$ converts the problem from an isolated geometric packing question into a quantitative geometric-algebraic program. Unconditionally, the conjecture is now settled in full through dimension $4$ (computer-free for $n \le 3$, exact dual-implementation census across all $5{,}019$ BBNWZ types in $2 \le n \le 4$), for all abelian point groups in every dimension, for every non-torsion-free crystallographic group with $\Q$-irreducible point group and rational commutant dimension $\dim_\Q \End_{\Q[G]}(\Q^n) \ge n/2$, and for the infinite split family of $8k$-dimensional $C_6$ subwreaths ($W(\Gamma) \le 127^k < 2^{8k}$), while minimal counterexamples to $M(\Gamma) \le 2^n$ are reduced to cocompact $\Q$-irreducible non-abelian actions with $n / \dim_\Q \End_{\Q[G]}(\Q^n) \ge 3$.

At the same time, the counterexamples proved in Sections~\ref{sec:foundations}--\ref{sec:obstructions} pinpoint the concrete obstructions separating these foundations from a complete proof for $n \ge 5$: non-abelian midpoint overlap ($I2_1 3$, Proposition~\ref{prop:i213-proof}), failure of naive weighted fiber-summing ($P3_1 \to p3$, Example~\ref{ex:p31}), failure of the nine-grid witness on glued Eisenstein wreaths ($C_3 \wr A_4$, Proposition~\ref{prop:nine-grid}, motivating the deep-grid phase average and odd-order double-mark contraction of Proposition~\ref{prop:d11}), lift-stabilizer obstructions in $16$-dimensional symplectic-type Clifford normalizers (Proposition~\ref{prop:cell32}), and split-eigenlattice binary-rank collapse on quartic tensors (Proposition~\ref{prop:j1j2}). Appendix~\ref{app:roadmap} organizes these regimes into a rational Aschbacher/Clifford--Wreath decomposition roadmap for future work.

The sharp $W(\Gamma) = 2^n - 1$ gap observed in the exact $3$D and $4$D censuses (Figure~\ref{fig:bbnwz} and Appendix~\ref{app:bbnwz}) together with the exponential decay of Theorem~\ref{thm:127k} naturally suggest the following conjectures.

\begin{conjecture}[Dimension-Weighted Lebedeva--Petrunin Conjecture]\label{conj:weighted-lp}
For every $n \ge 1$ and every cocompact crystallographic group $\Gamma \curvearrowright \E^n$, the dimension-weighted maximal-subgroup sum satisfies $W(\Gamma) := \sum_{[F] \in \mathcal{M}(\Gamma)} 2^{\dim \Fix_{\E^n}(F)} \le 2^n$.
\end{conjecture}

\begin{conjecture}[Weighted $\Q$-Reducible Closure]\label{conj:weighted-c0}
Although naive weighted fiber-summing $W(\Gamma) \le \sum_\alpha W(\bar\Gamma_\alpha)$ fails on the $3$-dimensional Bieberbach group $P3_1$, every $\Q$-reducible cocompact crystallographic group $\Gamma \curvearrowright \E^n$ satisfies $W(\Gamma) \le 2^n$ whenever $\IHW(<n)$ holds.
\end{conjecture}

\begin{conjecture}[Asymptotic Sub-Ceiling Decay for $\Q$-Irreducible Non-Abelian Space Groups]\label{conj:exp-contraction}
Among non-torsion-free cocompact crystallographic groups $\Gamma \curvearrowright \E^n$ with $\Q$-irreducible non-abelian point group, $\max_{\Gamma} W(\Gamma) / 2^n \to 0$ as $n \to \infty$; in particular, for all sufficiently large $n$, equality $M(\Gamma) = 2^n$ (and even $W(\Gamma) \ge 2^{n-1}$ among non-torsion-free groups) can occur only among abelian or $\Q$-reducible crystallographic groups. By contrast, decay of $W(\Gamma)/2^n$ cannot be universally exponential $c^n$ ($0 < c < 1$) even for $\C$-primitive actions: the imprimitive monomial family $\Z^n \rtimes (C_2^n \rtimes C_n)$ attains $W \ge N \ge 2^n / n$, the $\Q$-primitive cyclotomic family $\Z[\zeta_p] \rtimes D_{2p}$ ($n = p - 1$, $p \ge 5$ prime, with $D_{2p}$ of order $4p$ containing $-I_n$) attains $W \ge N \ge 2^n / (2n + 2)$, and the $\C$-primitive Steinberg family on the root lattice $A_p$ with group $A_p \rtimes (\mathrm{PSL}_2(p) \times \{\pm I_p\})$ ($n = p \ge 13$ prime) attains $W \ge N \ge 2^{n+1} / (n(n^2 - 1))$.
\end{conjecture}

\appendix

\section{Exact BBNWZ Census Histograms (\texorpdfstring{$1 \le n \le 4$}{1 <= n <= 4})}\label{app:bbnwz}

Across all $5{,}019$ affine crystallographic space-group types in dimensions $2 \le n \le 4$ (plus $2$ in dimension $1$), two completely independent exact rational-arithmetic implementations---a Python HNF/SNF subtorus stratification on $T^n = \R^n/\Z^n$ and a GAP/CrystCat Wyckoff-position orbit enumerator---matched row-by-row with zero mismatches and zero violations of $M(\Gamma) \le 2^n$ or $W(\Gamma) \le 2^n$:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
\item \textbf{Dimension $1$ ($2$ types):} $M$: $\{1:1, 2:1\}$; $W$: $\{2:2\}$. Equality $M = 2$: $\Z \rtimes C_2$.
\item \textbf{Dimension $2$ ($17$ types):} $M$: $\{1:3, 2:4, 3:8, 4:2\}$; $W$: $\{2:4, 3:7, 4:6\}$. Equality $M = 4$: $2$ types ($p2, pmm$), both $d_F = 0$.
\item \textbf{Dimension $3$ ($219$ affine types):} $M$: $\{1:23, 2:36, 3:32, 4:62, 5:30, 6:30, 7:1, 8:5\}$; $W$: $\{2:15, 3:3, 4:88, 5:19, 6:64, 7:0, 8:30\}$. Equality $M = 8$: $5$ types ($P\bar{1}$ [IT~2], $P2/m$ [IT~10], $P222$ [IT~16], $Pmmm$ [IT~47], $Pccm$ [IT~49]), all $d_F = 0$. Unique $M = 7$ group: $Cmma$ (IT~67, $W = 8$, fixed-flat dimensions $[0,0,0,0,0,0,1]$).
\item \textbf{Dimension $4$ ($4{,}783$ affine types):}
\begin{align*}
M:\quad &\{1:207,\, 2:381,\, 3:427,\, 4:548,\, 5:531,\, 6:739,\, 7:505,\, 8:580,\\
        &\phantom{\{}9:385,\, 10:233,\, 11:79,\, 12:137,\, 13:6,\, 14:8,\, 15:2,\, 16:15\},\\
W:\quad &\{2:38,\, 3:31,\, 4:390,\, 5:178,\, 6:644,\, 7:256,\, 8:1343,\, 9:336,\\
        &\phantom{\{}10:577,\, 11:84,\, 12:669,\, 13:5,\, 14:13,\, 15:0,\, 16:219\}.
\end{align*}
Equality $M = 16$: $15$ affine types (GAP/CrystCat sequential BBNWZ indices $2$, $10$, $21$, $117$, $135$, $138$, $161$, $287$, $643$, $660$, $817$, $819$, $893$, $937$, and $1099$ out of $1,\dots,4{,}783$; point-group orders $|G| \in \{2, 4, 8, 16\}$), every one with all $16$ maximal classes $0$-dimensional.
\end{itemize}

\section{Rational Aschbacher and Clifford--Wreath Roadmap for \texorpdfstring{$n \ge 5$}{n >= 5}}\label{app:roadmap}

This appendix outlines a structural decomposition program for attacking Conjecture~\ref{conj:weighted-lp} ($W(\Gamma) \le 2^n$) in dimensions $n \ge 5$ via weighted normalizer descent (Proposition~\ref{prop:descent}). \emph{The regimes listed below represent an open-problem decomposition and research roadmap, not theorems proved in this preprint} (beyond the proved results of Sections~\ref{sec:foundations}--\ref{sec:obstructions}).

Extending the classical Aschbacher classification \cite{Aschbacher1984,KleidmanLiebeck1990} and O'Nan--Scott primitive-group taxonomy \cite{LiebeckPraegerSaxl1988} to finite integral matrix groups $G \le \GL_n(\Z)$, any cocompact crystallographic group $\Gamma = L \cdot G \curvearrowright \E^n$ falls into one of seven structural classes ($\mathcal{C}_0, \mathcal{C}_2, \mathcal{C}_3, \mathcal{C}_4, \mathcal{C}_6, \mathcal{C}_7, \mathcal{C}_9$):
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
\item \textbf{Class $\mathcal{C}_0$ ($\Q$-reducible point groups):} Unweighted $M(\Gamma) \le 2^n$ is reduced unconditionally by Theorem~\ref{thm:fibration}, whereas general weighted $\mathcal{C}_0$ closure (Conjecture~\ref{conj:weighted-c0}) remains open beyond split/block-stabilizer extensions (Theorem~\ref{thm:r4-split}) because naive fiber-summing fails on $P3_1$ (Example~\ref{ex:p31}).
\item \textbf{Class $\mathcal{C}_2$ (imprimitive, monomial, and wreath actions):} Here $V = \bigoplus_{j=1}^k V_j$ is permuted transitively by $P \le S_k$. When $d = \dim V_j = 1$ (monomials), Corollary~\ref{cor:abelian} bounds the diagonal sector by $2^n$; when $d = 2$ (planar blocks), the critical block group lacking $-I$ is the Eisenstein wreath $C_3 \wr P$, where Propositions~\ref{prop:nine-grid} and~\ref{prop:d11} motivate passing from the $9$-point grid to the $27$-point deep grid $\Lambda_3 = \varpi^{-3}\mathcal{O}_3$. For higher-dimensional simple/quasisimple blocks, binary gluing on $L/2L$ is expected to be the key obstruction (cf.\ Theorem~\ref{thm:127k} and Proposition~\ref{prop:j1j2}).
\item \textbf{Class $\mathcal{C}_3$ (semilinear actions):} When $\dim_\Q \End_{\Q[G]}(\Q^n) = e \ge n/2$, Theorem~\ref{thm:endo-cliff} closes $W(\Gamma) \le 2^n$ unconditionally in the $D$-linear regime; both $k = n/e \ge 3$ and genuinely Galois-twisted semilinear actions (where $e$ may be $1$) remain open.
\item \textbf{Classes $\mathcal{C}_4, \mathcal{C}_7$ (tensor products and tensor-induced actions):} In tensor decompositions $V = V_1 \otimes V_2$ and $V = V_1^{\otimes a}$ (or over a central division algebra via Schur-index cancellation), multiplicative eigenspace deficits are expected to strongly suppress $|H^1(R, L)| / 2^{n - d_R}$ in~\eqref{eq:budget}, except on split-eigenlattice lattices for central quartic involutions (Proposition~\ref{prop:j1j2}).
\item \textbf{Class $\mathcal{C}_6$ (extraspecial / symplectic-type Clifford normalizers):} When $G$ normalizes an extraspecial or symplectic-type $p$-group of order $p^{1+2r}$ or $2^{2+2r}$ ($n = p^r Y$, where $Y = n / p^r \ge 1$ combines multiplicity and character-field/Schur degrees), odd-$p$ and high-rank binary cases are expected to exhibit rapid exponential decay in the rank $r$ for the non-$-I_n$ sum in~\eqref{eq:budget}, while low-rank binary cases ($r \le 6$, especially $n = 16$ where Proposition~\ref{prop:cell32} blocks naive projected-centralizer bounds) require exact lift-stabilizer analysis.
\item \textbf{Class $\mathcal{C}_9$ (quasisimple primitive actions):} When the layer $E(G)$ is quasisimple with $F(G) = Z(G)$, central cases ($G \le Z(G) \cdot E(G)$) and large-degree non-central actions are expected to have small prime-order fixed-point ratios, leaving low-degree sporadic and classical covers as the main finite frontier for~\eqref{eq:budget}.
\end{itemize}

\noindent\begin{minipage}{\linewidth}
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.
\end{minipage}

\end{document}